\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdfauthor={Peter Graham},pdftitle={Singularities are improbable for the Newtonian six-body problem in dimensions d ≥ 4 and seven-body problem in d ≥ 7}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\eps}{\varepsilon}
\newcommand{\cost}{\lesssim_{\log}}
\newcommand{\dd}{\,d}
\newcommand{\cm}{\mathsf C}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\title{Singularities are improbable for the Newtonian six-body problem in dimensions d ≥ 4 and seven-body problem in d ≥ 7}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 31, 2026}
\begin{document}
\maketitle
\begin{center}\small Revised January 1, 2027\end{center}
\begin{abstract}
For six bodies in $d\ge4$ and seven in $d\ge7$ with the Newtonian $1/r$ potential in $\mathbb{R}^d$ and arbitrary fixed positive masses, we prove that Lebesgue almost every choice of initial positions and velocities gives collision-free motion for all time.
Barry Simon asked the corresponding question in three dimensions, which we do not treat.
If OpenAI's report of finite-time escape on sets of positive volume in dimensions two and three is correct, four is the least dimension among $d\ge2$ with global motion almost everywhere for six bodies.
Extending the argument in the five-body preprint submitted by Toru Tanaka, we bound the gain in binding energy of a pair during a close triple encounter.
We give a written proof throughout, and Lean independently proves both conclusions for $d\ge10$.

This work has not yet been reviewed by experts. The proofs, Lean formalization and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}
An orbit with the Newtonian $1/r$ potential in $\mathbb{R}^d$ can end in
finite time without a collision. Xia \cite[Theorem 1.2]{Xia} constructed
such orbits for five bodies in three dimensions. How large is the set of initial
states with finite lifetime? Simon's Problem 1A \cite{S} asks for
a proof that in three dimensions the set of initial conditions
without global solutions ``has measure zero in $\R^{6N}$''.
Saari \cite[Theorem 1]{Sa} proved this for four bodies.
The preprint submitted by Toru Tanaka
\cite[Theorem 1.1, Lemma 3.1(ii) and Section 9]{T} proves it for five
and supplies the displacement argument we adapt in Appendix~\ref{sec:tools}.

We follow Albouy and Dullin \cite[arXiv version, p.~1]{AD} in keeping
the $1/r$ potential as the dimension varies. We do not treat the Gauss-law potential
$1/r^{d-2}$ for $d\ge4$.

\begin{theorem}\label{thm:main}
Fix an integer dimension $d$ and positive masses $m_1,\ldots,m_N$.
Suppose that $N=6$ and $d\ge4$, or that $N=7$ and $d\ge7$.
For Lebesgue almost every $(q(0),q'(0))\in(\R^d)^N\times(\R^d)^N$,
the classical solution of
\[
 q_i''=\sum_{j\ne i} m_j\,\frac{q_j-q_i}{|q_j-q_i|^3}
\]
exists for all $t\in\R$ and has distinct positions at every time.
\end{theorem}

Section~\ref{sec:proof} proves Theorem~\ref{thm:main} by hand,
using Appendices~\ref{sec:tools}--\ref{sec:high} and~\ref{sec:seven-high}.
In dimensions two and three, for arbitrary fixed positive masses,
OpenAI \cite[Theorem 1.1(i)]{O} reports global motion almost everywhere
for $N\le5$. For $N\ge6$ it reports that for any $\tau>0$, a set of
positive phase volume has forward lifetime $T_+<\tau$ with diameter
tending to infinity as $t\uparrow T_+$. This would answer Simon's
question negatively for $N\ge6$. Together with Theorem~\ref{thm:main}
it would make four the least dimension among $d\ge2$ with global
motion almost everywhere for six bodies. For seven we leave $d=4,5,6$ undecided.

For the $1/r$ potential, Graham's exponent test
\cite[Theorem 1 and Lemma 2]{G} gives the result for six bodies in
$d\ge10$ and seven in $d\ge20$. Theorem~\ref{thm:main} lowers these
bounds to four and seven.\footnote{For $\alpha=1$ the three exponents
are $13-2d$, $9-d$, $9-d$ for six bodies. For seven and $d\ge7$,
Graham's $m=4$, $g=5$, $E_m=10$, $\sigma=2$ give $21-2d$, $17-d$,
$19-d$. Since $p_i=m_i u_i$, the change from momenta to velocities
has constant Jacobian $\prod_i m_i^{-d}>0$.}
Appendix~\ref{sec:tools} derives the stopping and volume estimates
adapted from Graham.
Alagappan \cite[item~13]{Alagappan} earlier announced that a finite-time
singularity forces the skew-symmetric angular momentum matrix to have rank at most $2N-4$ and
that singular data have measure zero for $d\ge2N-2$. This includes
six bodies for $d\ge10$ and seven for $d\ge12$.
The announcement contains no proofs.

Concurrently, Jingzhi Chen \cite[Theorem 1.1]{Chen} proves by symplectic
displacement that for $N,d\ge2$ and either fixed time direction,
the union of finite-time
escape and superhyperbolic motion has empty interior in the full
collision-free phase space. In the latter case the lifetime in that
direction is infinite and the diameter divided by $|t|$ tends to infinity.

Collisions form a null event \cite[Theorem 2.5]{FK}.
Quaschner \cite[Theorem 1]{Q} proves nullity of singular initial
states when every unbounded cluster contains four particles, under
the stated hypotheses on the final cluster decomposition and asymptotic
directions.

For six bodies in three dimensions, Cowgill proves two null-set
theorems. Both require uniform bounds on scaled speeds and separations
and a bound pair uniformly away from radial motion
on specified flight intervals.\footnote{Fix positive masses, a compact
collision-free set of initial states, $T>0$, $0<c<1<C$ and $s_0\ge2$
in the first result or $H\ge1$ in the second. Each configuration
requires one solution regular from time zero through the last endpoint
within $[0,T]$. For $V\ge2$, multiply lengths by $V^2$, speeds by
$1/V$ and elapsed times by $V^3$. Both scaled flight times lie in
$[cL,CL]$, where $L\ge1$ is the scaled exterior length.}

The full two-sided hypotheses of \cite{C} require an isolated triple
with admissible backward and forward flights at arbitrarily large
speed scales $V$. For exterior scale $R>0$, $L=V^2R$ need not grow with $V$.
The full two-arrival hypotheses of \cite{CA} require three close triples
along the prescribed itinerary with successive forward arrivals at
distinct targets. Here $V$ and $L$ must be arbitrarily large together.
Throughout both flights, including contacts, scaled speeds stay
bounded above and all scaled pair distances bounded away from zero.

We assume no return bound.
Lemma~\ref{lem:visits} derives one at each scale from disjoint incoming
crossings (Appendix~\ref{sec:visits}.5).

An AI preprint sponsored by Ashish Bora
\cite[Definition 2.1 and Theorem 3.1(a)]{Bora} models escape under
a scaling law for the flux of traveling bound pairs. Its cases include
six bodies in dimension four.
The least body count giving positive volume of finite lifetimes in
higher dimensions is beyond our scope.

\section{Proof overview}
For six bodies in $d=4,5$ and seven in $d=7$ we count departures
from close triple encounters, called visits. From Appendix~\ref{sec:tools} we derive the departure
estimate in Appendix~\ref{sec:flight}. It bounds fast ejections, so we
can isolate and count visits (Appendix~\ref{sec:visits}), then control
binding between them (Appendix~\ref{sec:bind}).
Section~\ref{sec:proof} combines the estimates.
Appendix~\ref{sec:seven-high} extends the argument to seven in $8\le d\le11$.

For six in $6\le d\le9$ we count arrivals after
bounding the net work per visit (Appendix~\ref{sec:high}).\footnote{In
the slab argument of Appendix~\ref{sec:high}.4 the two large-factor
comparisons mean $D_*\ge C W^{-2}$ and $w^2\ge C/D$, with sufficiently
large fixed constants, possibly different.}

For six in $d\ge10$ and seven in $d\ge12$ we use angular momentum
rank. Each contribution $x\wedge p=xp^{\mathsf T}-px^{\mathsf T}$
has rank at most two. Section~\ref{sec:verification} describes the independent
Lean proofs for $d\ge10$.

At a large speed scale $v$ we track pair binding in units of $v^2$,
extending the argument in the preprint submitted by Tanaka (Lemma~\ref{lem:binding} and
Appendix~\ref{sec:bind}.1--\ref{sec:bind}.2).
Write $e_{ij}$ for a pair's kinetic energy in its center frame
minus $m_im_j/|q_i-q_j|$. A bound pair has $e_{ij}<0$ and binding
energy $-e_{ij}$. Binding of at least $cv^2$ for fixed $c>0$
forces the separation to be at most $Cv^{-2}$.

On a fixed compact box of collision-free initial states the smoothed
count of strongly bound pairs starts at zero for large $v$. Outside a set of
vanishing volume, a finite lifetime within our time horizon would
force some pair's binding to reach $v^2$, bringing the count to at
least one. Between visits we replace the count by a function of
small total variation, with negligible total error at the endpoints.
The count must therefore rise during visits.

There may be many slow departures, but each contributes little.
At exit speed $w$ relative to the pair's center, the third body's
kinetic energy contributes $O(w^2)$ to the binding gain bound,
even if the pair has changed.
Dividing by $v^2$ gives the weight $(w/v)^2$ in \eqref{eq:increase}.
We bound the remaining errors separately.

At a fast departure we use a Kepler orbit to correct the velocities
of the departing body and pair center. An edge joins two exterior
particles or one of them to either of these two points. Write
$J=|L\wedge V|$ for its angular momentum norm, with separation $L$
and corrected relative velocity $V$ at departure.\footnote{In
Appendix~\ref{sec:flight}.2, let $X(\tau)$ start at $L$ and integrate
the corrected relative velocity. For $|V|>1$ in the projection
estimate, $a(\tau)=X(\tau)\cdot V/|V|$ satisfies $a'(\tau)\ge |V|/2$.
The integrand there is $1/(a(\tau)^2+(J/|V|)^2)$.}
On a finite-ending orbit, outside a null set, Appendix~\ref{sec:flight}.1
bounds $J$ for one edge, $J$ under a different cutoff for a short,
slow exterior pair, or $J_1J_2$ for two edges sharing an endpoint.
All endpoints can lie outside the triple.

For relative momentum $p$ and crossing scale $s$, the rate
$(|p|/s)(|p|/v)^2$ in \eqref{eq:rate} has vanishing phase integral
over the allowed states. Volume preservation \eqref{eq:occ} thus makes
the accumulated weight small outside a set of vanishing volume.
This rules out the required gain during visits.

For seven bodies, measure the four exterior positions from the
triple's center of mass. These vectors span at most four dimensions.
In each additional direction perpendicular to their span, the angular
momentum constraint on the conjugate momenta cancels the extra radial
factors in the position density (Appendix~\ref{sec:tools}.3).
The inner volume estimate then saves a factor
$v^{-1.999}$ per added dimension. Appendix~\ref{sec:seven-high}
checks the remaining estimates, including the isolation of the triple
and the error in replacing the binding between visits.

\section{Three estimates and the proof}\label{sec:proof}
For the next three lemmas take $(N,d)=(6,4),(6,5)$ or $(7,7)$.
Fix a compact box of collision-free states and a horizon $T>0$.
Consider orbits with maximal forward time $t_+\le T$. All estimates
concern regular points before $t_+$. Constants may depend on the box,
masses and $T$. Write $\lesssim$ for an inequality up to such a constant
and $\asymp$ for two such inequalities. Use canonical momenta
$m_i\dot q_i$, a constant change of volume. The total energy, angular
momentum about the center of mass, and center position and velocity
stay bounded.

For a triple let $\cm$ denote its center, $x$ the separation of a closest
pair (break ties by label), and $y$ the vector from the pair center $g$
to the third body $f$. With reduced masses $\mu_x,\mu_y$ the corresponding
momenta are $p_x=\mu_x\dot x$ and $p=\mu_y\dot y$ in that choice of
coordinates. Put
\[
 S^2=\mu_x|x|^2+\mu_y|y|^2,\qquad
 \Lambda=x\wedge p_x+y\wedge p .
\]
Here $S$ is the mass-weighted radius about the triple's center and
$\Lambda$ its internal angular momentum (spin). Both are independent
of the choice of pair. Both longer distances and $|y|$
are comparable to $S$, by the triangle inequality and the closest-pair
choice. The outer points are $\cm$ and the $m=N-3$ remaining particles.
Let $Q$ be their least separation. Take $v\to\infty$ and set
\[
 h=v^{-2+\eps},\qquad \lambda=vh,\qquad s=v^{-a},\qquad q=v^{-\gamma},
 \qquad
 (\eps,a,\gamma)=
 \begin{cases}
 (.004,.75,.70)& N=6,\\
 (.001,.79,.77)& N=7 .
 \end{cases}
\]
Here $q$ without an index denotes a length. The close-approach radius
$h$ is much smaller than the crossing scale $s$, itself much smaller
than the outer separation $q$ required during a visit. We write
$h\ll s\ll q$, where $\ll$ means little-oh.

Start at time zero with both tests active. Stop when a pair energy
$e_{ij}$ reaches or falls below $-v^2$, giving this test priority
at ties. If a triple reaches $S=h$ first, mark as a visit the interval
from its last crossing of $S=2s$ before the hit to its first such
crossing afterward. Resume both tests at exit. The intervals left
outside visits are the ordinary pieces.

Lemmas~\ref{lem:binding}--\ref{lem:visits} use these hypotheses and justify the
construction. For each $v$ we discard a set of initial states in the
box whose Lebesgue outer measure tends to zero as $v\to\infty$.
All $o(1)$ bounds are uniform on the remaining orbits.

Here is how the estimates fit together. By Lemma~\ref{lem:visits}
the procedure reaches an energy stop after $O(1+Tv/s)$ disjoint
visits. Let $H^*$ be total energy less the outer kinetic and potential
energies with the triple replaced by its mass at $\cm$. The sum of
the variations of $H^*/v^2$ over all visits is $o(1)$. Throughout
each visit $Q\ge q$, $|\Lambda|\lesssim\lambda$, the outer positions
and speeds are $O(v)$ and $|p|\lesssim v$ for $S\ge h$.

Take a smooth nonincreasing cutoff $G$ equal to one below $-.9$
and zero above $-.6$. By Lemma~\ref{lem:binding} the smoothed count of strongly bound pairs
$B=\sum_{i<j}G(e_{ij}/v^2)$ admits a replacement on ordinary pieces
with total variation $o(1)$ summed over the pieces. It starts at zero,
ends at least at one and differs from $B$ at each visit endpoint by
$O((v^2s)^{-3})$. Thus the increase must come from visits.

Consider the outgoing states of Lemma~\ref{lem:flight}. In particular,
$S$ is increasing through $[s,2s]$, the closest pair has energy
$e_{ij}\le-cv^2$ for fixed $c>0$ and $|p|\gtrsim v^{.40}$.
On each remaining orbit the lemma bounds the integral of
$(|p|/s)(|p|/v)^2$ over the times spent in these states by $o(1)$.
The times need not lie in a designated visit.
The departure estimate needs no control of later speeds. We give the
precise hypotheses and proofs in Appendices~\ref{sec:bind}--\ref{sec:visits}.

For six bodies in dimensions six through nine the proof below uses
the different stopping rule and visits of Appendix~\ref{sec:high}.1.
We stop at the first pair energy or triple diameter threshold and
count arrivals into selected isolated triple encounters.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
This theorem is proved by hand and is not machine-checked in this paper.
For seven bodies in $d\ge8$ apply Proposition~\ref{prop:seven-high},
proved separately in Appendix~\ref{sec:seven-high}. The seven-body
case left here is $d=7$.
For six bodies with $d\ge10$ we use the rank argument of Albouy and Dullin
\cite{AD}, who discuss three bodies in four dimensions and the
five-body example in dimension eight. In relative Jacobi coordinates
angular momentum is a sum of five simple bivectors. It has rank ten
almost everywhere, by polynomial minors and the example of five
positions and five momenta along distinct axes. If the closest
distance tends to zero along a sequence, take the same closest pair
on a subsequence and use it as first coordinate. Its wedge is
$O(\sqrt{|x|})$ by energy conservation. The remaining four terms have
sum of rank at most eight, a closed condition, contradicting rank ten.
Thus distances are bounded below, speeds bounded, and the solution
global. For six bodies in dimensions six through nine,
Appendix~\ref{sec:high} proves that in each box the initial states
with forward lifetime at most $T$ have measure zero. At a pair stop
the retained visits must account for a fixed positive amount of
normalized net work. A triple stop gives a visit of weight one.
The phase integral of the corresponding weighted arrival rates,
even with the logarithmic loss in counting crossings, tends to zero.

We prove the same assertion in the remaining cases using the three lemmas.
At either end of a visit only its closest pair can contribute to $B$.
Writing $e$ for its energy, we have throughout $s\le S\le2s$
\[
 H^*=e+\frac{|p|^2}{2\mu_y}+O(1/s).
\]
Indeed the two other potentials are $O(1/s)$ and the error from replacing
the triple by its monopole is $O(S^2Q^{-3})$, by cancellation of the
first moment. Monotonicity and the Lipschitz bound on $G$ show that
the positive increase of $B$ across a visit is at most
\begin{equation}\label{eq:increase}
 C\left(\operatorname{Var}(H^*/v^2)+
 \frac{s^{-1}+|p_{\rm out}|^2}{v^2}\right).
\end{equation}
The incoming kinetic energy enters with favorable sign. Count just
visits with positive exit cutoff, hence exit energy $\le-.6v^2$.
Use the final crossing from $S=s$ to $2s$.

If $|p_{\rm out}|\le v^{.40}$, Lemma~\ref{lem:visits} gives
$H^*\le-.5v^2$ throughout this crossing. A unique pair stays close
with $e\le-.4v^2$. The crossing takes at least $cs/v^{.40}$ time.
Indeed on a shorter interval $|\dot p|\lesssim s^{-2}$ gives change
$O(1/(sv^{.40}))=o(v^{.40})$, and $S\dot S=x\cdot p_x+y\cdot p$
then gives $|\dot S|\lesssim v^{.40}$, since $|x||p_x|\lesssim1/v$.
Thus the second terms in \eqref{eq:increase} sum to
$O(Tv^{1.20}/(sv^2))=o(1)$.

For $|p_{\rm out}|>v^{.40}$, work backward from exit while the same
pair has $e\le-.3v^2$
and $|p|$ stays within a factor two of $|p_{\rm out}|$. Then
$|y\wedge p|\lesssim\lambda+1/v=o(s|p|)$, so
$|\dot S|\asymp|p_{\rm out}|$ with positive sign at exit and hence
throughout. The momentum change is $O(1/(s|p_{\rm out}|))=o(|p_{\rm out}|)$.
The displayed energy formula and Lemma~\ref{lem:visits} give change
$o(v^2)$ in $e$. Thus both bounds persist back to $S=s$.
The crossing lasts at least $cs/|p_{\rm out}|$ and
$|p|\asymp |p_{\rm out}|$ throughout. Hence the time integral of
\eqref{eq:rate} is at least $c(|p_{\rm out}|/v)^2$, which controls
the second term in \eqref{eq:increase} since
$s^{-1}=o(|p_{\rm out}|^2)$.
The crossings are disjoint, so Lemma~\ref{lem:flight}
bounds their sum by $o(1)$.

By Lemma~\ref{lem:binding} the endpoint errors together are
$O((1+Tv/s)(v^2s)^{-3})=o(1)$. This contradicts the required increase
from zero to at least one. Thus the initial states in the box with
$t_+\le T$ have measure zero. Taking countably many boxes and integer
horizons gives nullity for finite forward lifetime. Reverse velocities
to obtain the assertion in both directions.
\end{proof}

\section{Verification and reproducibility}\label{sec:verification}
Below dimension ten no case of Theorem~\ref{thm:main} is proved in Lean.
Its proof in Section~\ref{sec:proof} and
Appendices~\ref{sec:tools}--\ref{sec:high} and~\ref{sec:seven-high}
uses no numerical input. For seven bodies Section~\ref{sec:proof}
treats $d=7$ and Proposition~\ref{prop:seven-high} covers $d\ge8$.
Theorem~\ref{thm:main}, Lemmas~\ref{lem:binding}--\ref{lem:visits}
and Proposition~\ref{prop:seven-high} are proved by hand and are
not machine-checked.

Lean independently proves global motion almost everywhere for
$d\ge10$ for both body counts. For six bodies see
\texttt{SixSeven.six\_high} (Lemma~\ref{lem:highlean}). For seven,
\texttt{SixSeven.Seven.seven\_high} (Lemma~\ref{lem:seven-rank})
uses angular momentum in place of the departure estimates in
dimensions ten and eleven. For seven in $d\ge12$,
\texttt{SixSeven.Seven.separated\_ae} also bounds all pair distances
away from zero for all time for almost every initial state, with a
state-dependent bound.

For six bodies in $d\ge4$ and seven in $d=7$ only,
\texttt{Challenge.reduction} (Lemma~\ref{lem:reduction}) assumes all four
premises of \texttt{SixSeven.Estimates}. For six bodies in $d=4,5$
and seven in $d=7$, Lean proves two of these premises separately,
the existence of visit schedules and the summable bound on crossing
charges. Appendix~\ref{sec:low-lean} gives both results and a separate
departure integral bound.
Appendix~\ref{sec:lean} gives the reduction and the supporting lemmas,
including the two power inequalities from Appendix~\ref{sec:high}
under the hypotheses of Lemmas~\ref{lem:qpower} and~\ref{lem:spower}.
The binding replacement, the averaging estimate in
Appendix~\ref{sec:bind}.1 and six-body nullity for $6\le d\le9$
remain outside Lean. Seven bodies in $d=8,9$ rely on the written proof alone.

Much of \texttt{lean/NBody/} adapts the
\href{https://github.com/tomato414941/truth-mines/tree/9f9652c82d9f9f5f19ca53dad8251969f47bb5d0/TruthMines/FiveBody}{five-body Lean formalization}
maintained by Toru Tanaka. The
\href{https://github.com/6/clank-lab/tree/six-seven-body-orbits-v4/results/six-seven-body-orbits}{bundle's README}
explains how to replay the proofs. The files \texttt{lean/Challenge.lean}
(Lemmas~\ref{lem:highlean}--\ref{lem:spower}
and~\ref{lem:schedules}--\ref{lem:outgoing}) and
\texttt{lean/Main/SevenAudit.lean} (Lemma~\ref{lem:seven-rank})
check the axioms used against propositional extensionality,
classical choice and quotient soundness.

\begin{appendices}

\section{Volume and motion estimates}\label{sec:tools}
For any nonnegative rate $L$ on phase space, Liouville's theorem gives
\begin{equation}\label{eq:occ}
 \int_{\rm box}\int_0^{\min(T,t_+)}L(\Phi_t z)\dd t\dd z
 \le T\int L(z)\dd z .
\end{equation}
For each $t$ change variables on the open domain of the time-$t$ map.
Thus if the right side is $\delta=o(1)$, we may suppose the inner
integral is at most $\sqrt\delta$, discarding volume at most
$\sqrt\delta$. We always restrict rates to the stated windows, including
the conserved bounds and the bounds on overall center motion. We use
$\cost$ to allow fixed powers of $\log v$ in volume estimates. Finite
choices of labels and dyadic shells in polynomial ranges cost at most
such factors. All uses of \eqref{eq:occ} involve state conditions alone,
even when the reason for counting those states involves the future.

\subsection{Before either test fires}
Call pairs at distance below $v^{-2}$ tight. They are disjoint since
$S\ge h$. Group them into their centers. All potentials between groups
are $O(v^2)$ and each internal energy is at least $-v^2$. Consequently
the center speeds and the unpaired speeds are $O(v)$, and each tight
energy is at most $Cv^2$. The same argument works for any fixed multiple
of the grouping radius. In a tight pair $|p_x|\lesssim |x|^{-1/2}$
and $|x||p_x|\lesssim 1/v$.

Each particle moves at most $10v^{-2}$ in time $\delta_0v^{-3}$,
for a sufficiently small constant $\delta_0$, on such an interval.
Truncate at the first violation. Two different tight partners in this
time would give an initial triple of diameter at most $42v^{-2}$.
A partner met once remains within $41v^{-2}$, so that the center speed
is $O(v)$. Between first and last contact the displacement is bounded
by the center travel plus $2v^{-2}$, and outside those times use the
unpaired speed. This proves the claim by the argument of the preprint
submitted by Tanaka.

A bound independent of how often the procedure restarts will be useful.
Write $I$ for the mass-weighted sum of squared distances to the overall
center. In the center frame with kinetic and potential energies $K,V$
we have $I''=4K+2V\ge-C$. Taylor's inequality back to time zero gives
$I\lesssim 1+|I'|$. The grouping above gives $|I'|\lesssim 1+v\sqrt I$,
so positions are $O(v)$.

\subsection{Shells and endpoints}
Fix all variables except the internal variables of a first pair.
For $|x|\le C v^{-2}$ with $|p_x|\lesssim |x|^{-1/2}$ the total
energy bound puts $|p_x|^2$ in an interval of bounded length for each
$x$. The volume is at most
\begin{equation}\label{eq:shell}
 C\int_0^{Cv^{-2}} r^{d-1-(d-2)/2}\dd r\lesssim v^{-d-2}.
\end{equation}
For another tight pair use width $O(v^2)$ from its own energy. Even
with weight $1+|p_x|/v$ this costs $O(v^{-d})$, by inserting
$v^2(1+r^{-1/2}/v)$ in the integral.

In particular a finite ending while the pre-test bounds hold on a
final interval is a null event for fixed $v$. Some distance must approach
zero along a sequence, by ordinary differential equation continuation.
A crossing of $[\xi,2\xi]$ takes at least $c_v\xi^{3/2}$ and the
volume in this shell is $O_v(\xi^{(d+2)/2})$ by the same integral.
Apply \eqref{eq:occ} and let $\xi$ decrease to zero. We will also use
this argument with other fixed bounds. It suffices that a close pair
have bounded internal energy, with all remaining positions bounded and
remaining momenta bounded except for disjoint pairs with the same
property. One may take a countable union over the constants.

\subsection{Angular momentum and relative coordinates}
For any independent linear relative positions $X_i$ completed to
coordinates after removal of the center, take conjugate momenta $P_i$.
The wedge sum $\sum X_i\wedge P_i$ is independent of this choice by
the inverse transpose rule. For $k\le d$ such vectors suppose their
sum of wedges lies in a ball of fixed radius about any fixed bivector.
The following argument explains the volume gain we use, also when
other variables have been fixed.

In a Gram--Schmidt frame $e_i$ write
$X_i=\sum_{j<i}t_{ji}e_j+r_i e_i$, $r_i>0$. Ignore the null set of
dependent vectors. The position density is a constant times
$\prod r_i^{d-i}$ in the triangular entries and frame measure.
Write $P_{ij}=P_i\cdot e_j$. For each component normal to the frame
the angular bound restricts the corresponding $k$ momenta with volume
factor $O(\prod r_i^{-1})$. Within the frame use components $i,j$,
$i<j$, in descending order of $i$ to solve for $P_{ij}$ with width
$O(1/r_i)$, keeping the lower triangle free. Indeed the terms apart
from $r_iP_{ij}$ are
$\sum_{\ell>i} X_{\ell i}P_{\ell j}-\sum_{\ell\ge j}X_{\ell j}P_{\ell i}$,
where $X_{\ell i}=X_\ell\cdot e_i$. The factors cancel the position
density exactly. Equivalently one integrates in bounded angular errors
and free momenta with flat triangular position measure.

For positions and momenta $O(W)$, $W\ge1$, this gives $O(W^{k(k+1)})$.
If the last position is $O(U)$, $U\lesssim W$, one gains $(U/W)^k$.
Alternatively fix the short vector and its momentum first, translating
the angular bound for the others. Together the estimates give
\begin{equation}\label{eq:qr}
 C W^{k(k-1)}\min\{(WU)^k,(WU)^d\}.
\end{equation}
In the departure counts, with $W\asymp v$, one may discard triangular
entries of magnitude below $v^{-60}$ when needed, at negligible cost
by the flat bound (also for a translated interval of this length
independent of that entry). For a distance below $v^{-60}$ one can
instead integrate its vector in a ball first. Even $v^{20}$ for all
outer variables and $O(v^2)$ for the rate leave room. Inverse first
powers in the remaining integrals cost only logarithms.

\section{Binding between visits}\label{sec:bind}
Use the ordinary pieces and exceptions defined in Section~\ref{sec:proof}.
\begin{lemma}[Binding between visits]\label{lem:binding}
Let $G$ be smooth and nonincreasing, equal to one below $-.9$ and zero
above $-.6$. On the ordinary pieces the function
$B=\sum_{i<j}G(e_{ij}/v^2)$ has a continuous replacement whose total
variation summed over those pieces is $o(1)$ outside the exceptions.
The errors at visit endpoints are $O((v^2s)^{-3})$ each. The replacement
is zero initially and at least one at an energy stop.
\end{lemma}
\begin{proof}
This lemma is proved by hand and is not machine-checked in this paper.
Assume the geometric conclusions of
Lemma~\ref{lem:visits}. Those conclusions will use only the pre-test
bounds and Lemma~\ref{lem:flight}. Work with one pair on the energy
band $[-1,-1/2]$ in units of $v^2$. Use units $v^{-2},v,v^{-3}$ for
length, momentum and time. Let $D$ be the least \emph{physical}
distance from its center to another particle, and $U$ the least
mutual distance among the other particles. On ordinary pieces
$D\gtrsim h$. Write $u_0=v^{-1.95}$. For $U\ge u_0$ all other
momenta in the scaled center frame are bounded.

\subsection{A uniform averaging estimate}
In this averaging argument $H$ denotes the scaled Hamiltonian and
$J$ the cotangent norm after regularization. Write
\[
 H=e+H_0(Y,P)+B_1(x,Y),\qquad
 e=|p_x|^2/(2\mu)-k/r,\qquad r=|x|,
\]
where $k$ is the pair mass product. The slow positions $Y$ are measured
from the pair center, $P$ are conjugate momenta, and $H_0$ has a fixed
positive kinetic form and the potentials after merging the pair.
$B_1$ is the difference of the true and merged potentials. Set
$R=v^2D$ and $\rho=v^2\min(D,U)$. On bounded $x$ the dipole cancels,
so $B_1$ and its fixed order $x$ derivatives are $O(R^{-3})$ and
each $Y$ derivative gains $O(\rho^{-1})$.

For any fixed integer $n\ge4$ we construct a smooth function on a
neighborhood of this band for $U\ge u_0$ with
\begin{equation}\label{eq:avg}
 A=e+O(R^{-3}),\qquad |\{A,H\}|\lesssim \rho^{-n}/r.
\end{equation}
For the application we fix an integer $n>3000$ before letting
$v\to\infty$, so $n\eps>3$ for both choices of $\eps$.
We include the uniformity argument since angular momentum inside the
pair can tend to zero. For background on Kepler averaging see \cite{F}.

Freeze an energy parameter $E$, set $\eta=H_0-E$ and regularize by
\[
 K_E=r(H-E)=r(|p_x|^2/(2\mu)+\eta)-k+rB_1 .
\]
At $E=H$, $\eta=-e-B_1$ lies in a compact positive interval. Enlarge
this interval and the bounds on $P,E$ slightly. On $K_E=0$ the
Hamiltonian vector field of $K_E$ is $r$ times that of $H$.

Put $b=\sqrt{2\mu\eta}$. The time-one Hamiltonian flow generated by
$-(u\cdot z)\log b$ takes new pair variables $(u,z)$ to
$(x,p_x)=(u/b,bz)$, shifting the slow variables by the flow of
$-\log b$ for time $u\cdot z$. Both $\eta$ and $u\cdot z$ are preserved.
The unperturbed Hamiltonian becomes
\[
 \omega(\eta)J-k,\qquad
 \omega=\sqrt{2\eta/\mu},\qquad J=|u|(1+|z|^2)/2 .
\]
Use $z$ as position and $-u$ as momentum, and lift inverse stereographic
projection to the cotangent bundle of the unit sphere. $J$ becomes
cotangent norm. Its flow $\phi_t$ has period $2\pi$ on a compact annulus
$0<c\le J\le C$ by unit speed great-circle motion. The annulus can
contain the required set in its interior since $\omega J=k-rB_1$
on $K_E=0$. The functions used in the perturbation extend smoothly
over the missing pole. Indeed $|u|=2J/(1+|z|^2)$, and up to signs the
entries of $u$ and $u\cdot z$ evaluate a covector on translations
and dilation. In coordinates $Z=z/|z|^2$ the fields become
$|Z|^2 e_i-2Z_i Z$ and $-Z$. This also handles the slow shift and $rB_1$.

For precision, work on slow position balls of radius $c_0\rho$ with
$R,\rho$ fixed at the center. Every distance remains comparable.
In these rescaled balls use bounds with all fixed orders of derivatives
in the rescaled positions, $P,E$ and compact sphere charts. The slow
shift changes $Y$ by $O(1)$ and $P$ by $O(\rho^{-2})$ with the same
derivative bounds by smooth dependence of its bounded-time flow.
The perturbation thus has size $M_3=R^{-3}$. Put
$M_j=R^{-3}\rho^{3-j}$. Fast brackets multiply size bounds and slow
brackets gain a further $\rho^{-1}$.

Suppose the transformed Hamiltonian is $\omega J-k$ plus terms of
size $O(M_3)$ commuting with $J$, and a remainder $L$ of size $O(M_j)$.
Use the time-one flow with generator
\[
 \chi=\frac{1}{2\pi\omega}\int_0^{2\pi}(t-\pi)L\circ\phi_t\dd t .
\]
Then $\{\chi,J\}=(L-\langle L\rangle)/\omega$ by integration by
parts, with brackets ordered as time derivative first. Pullback
replaces $L$ by its circle average up to $O(M_{j+1})$. Indeed the
bracket with $\omega$ is slow, and terms involving two small factors
are $O(M_3 M_j)$ or smaller. The integral remainder in Taylor's formula
along the flow has the same derivative bounds, since the vector field
is $O(M_j)$ in rescaled charts. Shrink the enlarged domains a fixed
amount at each of finitely many steps. These formulas use the actual
functions of $Y$, so the local estimates give a single construction.

Transport $J$ back after reaching order $n$, obtaining $\widetilde J$
differing by $O(M_3)$ in regular coordinates and with bracket against
$K_E$ of size $O(M_n)$. Take $A=-\mu k^2/(2\widetilde J^2)$ at $E=H$.
Since $\omega J=k-rB_1$, this equals $-\eta+O(M_3)=e+O(M_3)$.
The parameter stays constant along the physical flow. Dividing by
$r$ gives \eqref{eq:avg}.

\subsection{Localization and summation}
Interpolate from $F=e+B_1$ to $A$ by a Lipschitz cutoff in $U/u_0$
which is zero up to one and one from two onward. Apply $G$ to the
result, extending by the original constants outside the band.
The errors are $O(R^{-3})=o(1)$, so these extensions agree in
neighborhoods of the band edges. At visit endpoints $D\gtrsim s$
for every contributing pair, since $Q\ge q$. This gives the endpoint
and stop assertions.

In physical time the cutoff derivative contributes at most
$C(v/u_0)(v^2D)^{-3}$ on the transition. For $U\le2u_0$ the derivative
of $F$ costs at most $Cv^{-5}D^{-4}$ times one plus the sum of other
tight internal speeds divided by $v$. Indeed the $x$ derivative
cancels the derivative of the pair energy, leaving just tidal potential
derivatives in $Y$ times relative speeds. The physical potential
difference has gradient $O(v^{-4}D^{-4})$ and we divide by $v^2$.

On a dyadic $D$ shell the relevant volume including this speed weight
is at most
\[
 C v^{-d-2}(vu_0)^d v^{m(m-1)}\min\{(vD)^d,(vD)^m\}.
\]
Use \eqref{eq:shell} on the binary and select a closest other pair.
If tight, use its weighted bound and then its center. Otherwise use
a relative position ball of radius $2u_0$ and momentum bound $Cv$.
Its spin is bounded. Also use a position of size $O(D)$ from the
binary center. When $U\lesssim D$ a merged center can be used for
this vector. When $U$ is much larger the nearest particle cannot be
tight and we use its own position, even if in the selected pair.
These two differences are independent and can be completed with
center differences. Apply \eqref{eq:qr} to the remaining $m$ vectors
including the $D$ vector. Further tight pairs each cost $O(v^{-d})$
and reduce the number of unrestricted vectors, which only improves
the bound (for $vD<1$ use the power $d$).

The powers after multiplying by the rates are as follows. Between the
listed distances use linearity in $\log D$. For six bodies $d=5$
only improves the $d=4$ row.
\[
\begin{array}{cc|rrr}
 N&\text{rate}&v^{-2}&v^{-1}&v\\\hline
 6&F&-4.80&-4.80&-6.80\\
 6&\text{cutoff}&-4.85&-3.85&-3.85\\
 7&F&-7.65&-4.65&-4.65\\
 7&\text{cutoff}&-7.70&-3.70&-1.70
\end{array}
\]
Thus \eqref{eq:occ} handles both. With the fixed choice $n\eps>3$,
\eqref{eq:avg} gives physical rate $O(v^{3-n\eps}/r)$. To integrate
it take a smooth nonnegative cutoff $\psi(e)$ equal to one on the
band and supported in $(-2,-.4)$. In scaled time
\[
 \frac{d}{dt_{\rm sc}}(\psi(e)x\cdot p_x)=\psi(e) k/r+O(1).
\]
Indeed on the support $r$ and $r|p_x|$ are bounded, and the tidal
acceleration is $O(r)$ so the energy derivative is bounded as well.
In physical time the integral of $\psi/r$ is bounded by a constant
times elapsed time plus $O(v^{-3})$ per ordinary piece. Their number
is $O(1+Tv/s)$, giving a bounded sum. This proves the binding estimate.
\end{proof}

\section{Departures}\label{sec:flight}
As in Section~\ref{sec:proof}, finite-ending orbits are those with
$t_+\le T$. We measure exceptions in the initial box.
For the last assertion below let $D_W$ be the exceptional set for
$|p|\asymp W$ at scale $W$. Apply the estimate afresh at $W=2^j v$,
using $h,\lambda,s,q$ at $W$ and keeping the comparison constants
fixed. The assertion is $\sum_{j\ge0}\vol(D_{2^jv})\to0$ as
$v\to\infty$.
\begin{lemma}[Departures]\label{lem:flight}
On finite-ending orbits consider outgoing states $S'>0$ with
$s\le S\le 2s$, $Q\ge q$, $|\Lambda|\lesssim\lambda$, outer positions
and speeds $O(v)$, closest pair energy $\le -c v^2$ and
$c v^{.40}\le |p|\le C v$ for fixed $c,C>0$. Outside the exceptions
the time integral over all these states of
\begin{equation}\label{eq:rate}
 \frac{|p|}{s}\left(\frac{|p|}{v}\right)^2
\end{equation}
is $o(1)$. For $|p|\asymp v$ the bounds for exceptional volume can
be summed over $2^j v$, $j\ge0$, still giving $o(1)$.
\end{lemma}
\begin{proof}
This lemma is proved by hand and is not machine-checked in this paper.
Work on a dyadic shell $|p|\asymp w$
with $w=v^z$ up to constant factors, $.40\le z\le1$.
The hard binary has $|x|\lesssim v^{-2}$, $|x||p_x|\lesssim 1/v$.
Hence $|y\wedge p|\lesssim\lambda$ and $y\cdot p\gtrsim sw$ by
the sign of $\dot S$. We follow the motion forward for elapsed time
$\tau$ toward the presumed finite endpoint.

\subsection{Comparison velocities}
Solve the two-body equations for the third body $f$ and the merged
pair $g$, from initial data $(y,p)$,
\[
 Y'=P/\mu_y,\qquad P'=-k_yY/|Y|^3 ,
\]
where $k_y$ is their mass product. Then $|Y|\asymp s+\tau w$.
Indeed assume a small constant times this lower bound for the projection
on the initial $y$ direction. The impulse is $O(1/(sw))=o(w)$
since $sw^2\to\infty$, improving the projection. Put
$p'=P(\infty)$, where the prime on $p'$ denotes this new variable.
The tail $p'-P(\tau)$ is $O(1/(w(s+\tau w)))$. At each time add
this tail to the actual relative momentum, keeping the triple center
velocity fixed. Call the resulting velocities of $f,g$ corrected.
The time integral of the absolute velocity correction up to $T$
is $O(w^{-2}\log v)$.

Call a pair of exterior particles an O edge, and one exterior particle
paired with $f$ or $g$ an F edge. For each edge use its initial
separation vector $L$, initial corrected relative velocity $V$ and
$J=|L\wedge V|$. Define
\[
 (\delta,b)=
 \begin{cases}
 (.35,\max(.30,.90-z))&N=6,\\
 (.20,\max(.24,.93-z))&N=7,
 \end{cases}
 \qquad Z_0=v^{1.02}.
\]
Modulo the null set of bounded single-pair endings in
Appendix~\ref{sec:tools}, one of the following is necessary.
\begin{enumerate}
\item An O edge has $J\le v^{-\delta}$ or an F edge has $J\le v^b$.
\item An O edge has $J\le v^{.04}$, $|L|\le v^{.42}$ and $|V|\le v^{.40}$.
\item Two edges sharing a vertex have $J_1J_2\le Z_0$. If both link
the same exterior particle $i$ to $f,g$, require also $|q_i-\cm|\ge1$.
\end{enumerate}

\subsection{Why an alternative must hold}
Suppose all fail. Mark edges with $J\le v^{.51}$. Two marked edges
cannot meet except for the two F edges at an exterior particle $i$
within distance one of $\cm$. At any such nearby $i$ with at least one marked
F edge, set \emph{both} its F edges aside. This requires $b<.51$:
failure of the first alternative gives $J>v^b$ on every F edge,
whereas marking requires $J\le v^{.51}$. Thus for $N=7$, $z=.40$,
where $b=.53$, no edges are set aside. Each marked edge not set
aside forces every neighbor to have angular norm $>Z_0/J$.

Continue with provisional bounds. For every edge of current length
$\ell$ require $\ell\ge c_0J/v$ and $\int_0^\tau\ell^{-2}\dd t\le K/J$.
Require $|f-g|\ge c_0(s+\tau w)$ and binary binding within a factor
two of its initial value. Take $c_0$ small, $K$ large, then $v$ large.
The initial bounds hold by $|V|\lesssim v$. The pair size is
$O(v^{-2})$, much smaller than all distances from $g$.
The $f,g$ mutual impulse is $O(1/(sw))$, and F impulses are
$O_K(v^{-b})$, improving the $f,g$ projection. The O impulses are
$O_K(v^\delta)$. All point velocities except the binary internal
motion are $O(v)$ and all edge lengths $O(v)$. Tidal work changes
binary energy by at most
\[
 C v^{-1}\big(1/(s^2w)+C_K v^{1-2b}\big)=o(v^2)
\]
using $|x||p_x|\lesssim1/v$ and $\ell\gtrsim v^{b-1}$ on F edges.

The integral of the absolute residual mutual acceleration after the
velocity correction is bounded up to mass factors by
\begin{equation}\label{eq:err}
 E_1=C_K\left(\frac{v^{-4}}{s^3w}+\frac{v^{-b}}{s w^2}\right).
\end{equation}
Indeed the finite size error from dipole cancellation integrates to
the first term. If $D_1$ is the supremum of the difference of the
actual relative momentum from $P$, the position difference is
$O(\tau D_1)$. Both trajectories project at least $c(s+\tau w)$
on the starting direction, by the impulse bounds. The difference
of the monopole forces thus integrates to $O(D_1/(sw^2))$. Absorb
this in the bound for $D_1$ from exterior and finite size impulses.
This proves \eqref{eq:err}. In both rows
\[
 E_1=O_K(v^{-.54}),\qquad v(E_1+w^{-2}\log v)=o(v^b),
\]
by substitution of $b$ at the given $z$.

For an unmarked edge not set aside the error from $L+\tau V$ is
$o(J/v)$. The corrected velocity change is bounded by $C_K$ times
$E_1+v^{-.51}$ plus the sum of reciprocal incident marked norms,
each $<J/Z_0$. The integrated tail is smaller than $J/v$ by a
power. The line stays at least $J/|V|$ from the origin, and its
inverse squared length integrates to at most $\pi/J$ on the real
line. This improves both provisional bounds.

For a marked edge not set aside, the wedge of actual separation with
corrected velocity retains norm at least $J/2$. Its own central force
has zero torque, and neighboring impulses give at most
$C_K vJ/Z_0$ in torque integral. For F edges add
$O(v(E_1+w^{-2}\log v))$ from the correction and residual, and
$O_K(v^{-4}v^{1-b}/J)$ from the $O(v^{-4}\ell^{-4})$ error in a
force involving $g$. All are $o(J)$. Corrected velocity changes by
$O_K(1/J+E_1)$ on F and $O_K(1/J)$ on O.

For F or for O with $J>v^{.04}$, this gives distance at least
$cJ/\max(1,|V|)$. If $|V|\le1$ the bound suffices over time $T$.
Otherwise integrate the corrected velocity from $L$. Its projection
on the initial velocity direction increases at speed at least $|V|/2$,
and the resulting path differs from the actual one by
$O(w^{-2}\log v)=o(J/v)$ for F and zero for O. Integrating the
reciprocal of the squared projection plus $(J/|V|)^2$ bounds the
inverse-square integral by $C/J$. For the remaining marked O edges
this works if $|V|>v^{.40}$ since $1/J<v^\delta$. Otherwise the
second alternative fails only if the initial length exceeds $v^{.42}$,
and the speed bound keeps at least half this distance.

Finally at a vertex $i$ with edges set aside, all incident O edges
are unmarked. For both F edges the line error is
$O_K(\tau v^{-b}+w^{-2}\log v)$. Both start at length $\le1+O(s)$,
so $|V|\gtrsim J$. For $\tau|V|\le4$ the error divided by $J/|V|$
is $O_K(v^{-2b}+v^{1-2z-b}\log v)=o(1)$. Beyond this range the
line has length at least $\tau|V|/2$ and the error is relatively
small. Line comparison again improves both bounds.

All improved integral constants are independent of $K$ for sufficiently
large $v$. Continuation therefore reaches the full remaining regular
interval with only the binary capable of approaching zero distance,
its energy bounded for fixed $v$. This proves necessity.

\subsection{Changing variables in the count}
At fixed $y$ the correction $p'-p$ has Lipschitz constant $O(1/(sw^2))$
on the outgoing cone. Repeat the two-path estimate above for two
reference trajectories, now bounding $D_1$ by the initial momentum
difference plus $O(D_1/(sw^2))$. Thus the inverse map is Lipschitz
with constant at most two. Comparison with radial initial momentum
gives $|y\wedge p'|\lesssim\lambda$.

First integrate $x,p_x$ by \eqref{eq:shell}. Change $p$ to $p'$,
then write $y=t'p'+e_\perp$ with $e_\perp\perp p'$,
$|e_\perp|\lesssim\lambda/w$, $|t'|\lesssim s/w$. The longitudinal
measure is $|p'|\dd t'$. Including \eqref{eq:rate}, this gives
\begin{equation}\label{eq:inner}
 C v^{-d-2} w^2\lambda^{d-1}(w/v)^2
\end{equation}
times outer volume and the allowed fraction of a radius $Cw$ ball
in $p'$. For six bodies we can always use $d=4$ in this expression
and in upper bounds on fractions below, since $\lambda/v<1$.

At fixed $t'$ subtract $\mu_y t'$ times velocity from each outer
position. This shear preserves volume and total angular momentum.
On an O edge it sends $L$ to $L-\mu_y t'V$, preserving $V$ and
$L\wedge V$. Thus the O wedge bounds in all three alternatives
are unchanged. Since $|\mu_y t'V|\lesssim sv/w=o(1)$, in the
second alternative we use the enlarged window
$|L-\mu_y t'V|\le 2v^{.42}$ and retain $|V|\le v^{.40}$.

For an F edge let $X$ be the shifted
separation of its exterior particle from $\cm$, and $u$ their
relative velocity. The corrected endpoint at $\cm+\alpha y$ has
velocity $\dot\cm+\alpha p'/\mu_y$. Hence
$L-\mu_y t'V=X-\alpha e_\perp$, so $J\le B$ implies
\begin{equation}\label{eq:F}
 |X\wedge(u+\theta p')|\lesssim B,\qquad
 \text{fraction}\ \lesssim\min(1,B/(Uw))^{d-1},\qquad |X|\asymp U,
\end{equation}
where $\theta=-\alpha/\mu_y$ takes two nonzero values of opposite
sign. The wedge error is $O(v\lambda/w)=o(1)$ and F bounds $B$
are at least $v^b$ in the counting bins. We need no lower bound
$q$ after shifting. Discard shifted lengths below $v^{-60}$ as in
Appendix~\ref{sec:tools}. Use dyadic upper bounds $B_i$ for $J_i$
above the first alternative thresholds, taking $B_1B_2\lesssim Z_0$
for the third alternative. We count the first alternative separately.

\subsection{Outer wedge restrictions}
Here and below use the triangular coordinates of Appendix~\ref{sec:tools}
with $k=m$ and cap $Cv$. The total outer angular momentum is bounded
because $|\Lambda|\lesssim\lambda$. For a specified outer pair of
length $\le U$ and wedge with its relative velocity of norm $\le B$,
take it first in Jacobi coordinates. Its volume bound is
\begin{equation}\label{eq:single}
 \cost v^{m(m-1)+1} U B^{m-1}\min(1,B)^{d-m}.
\end{equation}
Indeed impose $|r_1P_{1j}|\lesssim B$, $2\le j\le m$, at fixed
angular residuals. This restricts $P_{21},\ldots,P_{m1}$ with
triangular determinant $r_2\cdots r_m$ since the other in-span
equations do not involve them. Each of the $d-m$ normal conditions
restricts a first normal residual with coefficient one. The diagonal
denominators cost logs. For the second alternative also replace one
$v$ by $v^{.40}$ for $P_{11}$.

For two O edges sharing an endpoint take the first edge as $X_1$,
the third particle from its pair center as $X_2$. The second tested
edge has position $X_2+\alpha X_1$ and velocity
$\beta P_2+\eta P_1$, all three constants nonzero. We claim bounds
\begin{equation}\label{eq:two}
 \cost
 \begin{cases}
 v^4 B_1^2 B_2^2 &m=3,\\
 v^8 B_1^3 B_2^3 &m=4.
 \end{cases}
\end{equation}
After normal elimination the position density is $\prod r_i^{m-i}$.
For $m=3$ the in-span angular components are
\begin{align*}
 &r_1P_{12}+t_{12}P_{22}+t_{13}P_{32}-r_2P_{21}-t_{23}P_{31},\\
 &r_1P_{13}+t_{12}P_{23}+t_{13}P_{33}-r_3P_{31},\\
 &r_2P_{23}+t_{23}P_{33}-r_3P_{32}.
\end{align*}
Use the flat measure at fixed components. The two outputs
$r_1P_{13}, r_2(\beta P_{23}+\eta P_{13})$ have bounds $CB_1,CB_2$.
As functions of the three entries of $P_3$ their largest two-row
minor in absolute value is comparable to
$r_3\max(r_3,|t_{13}|,|t_{23}|)$, by the last two equations.
Thus those entries cost at most $CvB_1B_2$ divided by this quantity.
Given $P_{21}$ the first equation and $|r_1P_{12}|\lesssim B_1$
cost $CB_1/|t_{12}|$ in $P_{22}$. The second edge's component
$12$ costs $CB_2/r_2$ in $P_{11}$ since its coefficient is
$-\eta r_2$. Only $P_{21}$ is free. The $r_1$ integral costs $v$,
and the integral in $r_3,t_{13},t_{23}$ costs $v$ up to logs,
proving the first line.

For $m=4$ retain density $r_1^3r_2^2r_3$ after normal elimination.
The first and second wedge rows against columns 3 and 4 cost
$CB_1^2B_2^2/(r_1^2r_2^2)$ in $P_{13},P_{14},P_{23},P_{24}$.
The five angular equations other than 12 cost at most
\[
 \frac{C v^3}{r_3r_4 |X_3\wedge X_4|\max(|X_3|,|X_4|)}
\]
in the eight in-span entries of $P_3,P_4$. Indeed the map to
$X_3\wedge P_3+X_4\wedge P_4$ has rank five. Rotating the position
matrix to singular axes shows that its nonzero singular values are
$\sigma_1,\sigma_1,\sigma_2,\sigma_2,\sqrt{\sigma_1^2+\sigma_2^2}$
where $\sigma_i$ are the singular values of $(X_3,X_4)$. Projection
away from 12 multiplies five-volume by the absolute 12 component of
the unit normal, the normalized Hodge dual of $X_3\wedge X_4$. This
component is $r_3r_4/|X_3\wedge X_4|$. The kernel costs $O(v^3)$.

The last equation costs $C/r_1$ in $P_{12}$ at fixed residual. As
above restrict $P_{22},P_{11}$ at costs $CB_1/|t_{12}|,CB_2/r_2$.
After cancellation the remaining denominators are
$r_2r_4|t_{12}|$ and the area and maximum above. Integrating the
reciprocal of the latter two over the first three rows $u,t$ of
$X_3,X_4$ costs $O(v^3)$, since it is bounded by
$1/(|u|^2 |t_{\perp u}|)$ with $t_{\perp u}$ the component perpendicular
to $u$ in three dimensions. The free $P_{21}$ and $r_1$ each cost $v$,
giving \eqref{eq:two}.

\subsection{Combining the restrictions}
For clarity the next table bounds outer volume times allowed momentum
fraction \emph{before} multiplying by \eqref{eq:inner}. The last
two rows distinguish a common exterior particle from a common target
$f$ or $g$. Logs and constants are suppressed.
\[
\begin{array}{l|cc}
 &m=3&m=4\\\hline
 \text{O},\ B=v^{-\delta}&v^8 B^3&v^{14}B^6\\
 \text{slow O},\ B=v^{.04}&v^{6+.42+.40}B^2&v^{12+.42+.40}B^3\\
 \text{F},\ B=v^b&v^9 B^3/w^3&v^{13}B^4/w\\
 \text{OO}&v^4 Z_0^2&v^8 Z_0^3\\
 \text{OF}&v^6 Z_0^2/w^2&v^{11}Z_0^3/w^3\\
 \text{FF, exterior}&v^7 Z_0^{5/2}/w^3&v^{13}Z_0^{9/2}/w^6\\
 \text{FF, target}&v^7 Z_0^2/w^3&v^{14}Z_0^3/w^6
\end{array}
\]
The O rows follow from \eqref{eq:single} and \eqref{eq:two}.
For slow O use $U=2v^{.42}$ and the $P_{11}$ restriction in
\eqref{eq:single}. With $B=v^{.04}$ the exponent is
$m(m-1)+.42+.40+.04(m-1)$, giving $6.90$ and $12.94$.
For a single F with $m=3$ take $X$ last in \eqref{eq:qr}, costing
$v^9U^3$, then use \eqref{eq:F}. With $m=4$ the shifted outer
wedge is at most $C(B+Uw)$, so use \eqref{eq:single} and
$U(B+Uw)^3\min(1,B/(Uw))^6\lesssim B^4/w$.

For OF with $m=3$ take O first and $\cm$ from its pair center second.
Then $|X_2+\alpha X_1|\lesssim U$ for fixed nonzero $\alpha$.
In the single O calculation restrict $P_{31}$ at cost $CB_O/r_3$
and either $P_{21}$ or $P_{22}$ at $CB_O/\max(r_2,|t_{12}|)$.
In $r_1,r_2,t_{12}$ the integral of the reciprocal maximum costs
$O(U^2)$ up to logs. Change $r_1$ to $t_{12}+\alpha r_1$ of range
$O(U)$, use $r_2\lesssim U$, and integrate in $t_{12}$ first.
This gives $v^6 U^2 B_O^2$ up to logs. Take two powers of
$B_F/(Uw)$. For $m=4$ take $\cm$ relative to the exterior center
last. With the first three positions fixed the last three off-diagonal
entries each have range $O(U)$. Replace $v^3$ by $U^3$ in the
single O bound and take three powers of $B_F/(Uw)$.

For FF with common exterior particle, $|q_i-\cm|\ge1$ before
the shear, so $|X|\ge1-O(sv/w)\ge1/2$ and $U\gtrsim1$.
Eliminating $p'$ from the two distinct coefficients in \eqref{eq:F}
gives $|X\wedge u|\lesssim B_{\max}$. Use \eqref{eq:single} and
the fraction for $B_{\min}$. The resulting powers of $U$ are
negative, and $B_{\min}\le\sqrt{B_1 B_2}$ gives the table.

For FF with common target take the two shifted separations last,
longer first, with lengths $U_2\ge U_1$ up to constants. For $m=4$
the flat measure gives $v^{13}U_2^3U_1^4$. Take three powers of each
fraction bound, using $U_1\lesssim v$. For $m=3$ put $a_i=B_i/U_i$.
Use as first column the remaining exterior separation from $\cm$.
The relative velocities are given by the momentum matrix $P$ times
a fixed positive definite matrix. Let $n$ be a unit vector in the
span perpendicular to the last two columns. Subtracting the projections
in \eqref{eq:F} gives $|n\cdot P l|\lesssim\max a_i$ for fixed
nonzero $l$, since the target is the same.

At fixed angular residuals vary $P$ by $X A$ with $X$ now the position
matrix and $A$ a fixed symmetric matrix satisfying $Al=e_1$ in column
indices. Symmetry preserves the wedge sum. The derivative of this
linear form has magnitude the first column's height above the other
two, at least $c r_1r_2r_3/(U_1U_2)$. The direction has length
$O(v)$ in the free coordinates. Slicing their box costs at most
$Cv^5 v\max(a_i)U_1U_2/(r_1r_2r_3)$. Off-diagonal lengths cost
$U_2U_1^2$. Multiply by $(\min a_i)^3/w^3$ and use
$(\min a_i)^3\max a_i\le a_1^2a_2^2$ and $U_1\lesssim v$.

After \eqref{eq:inner} the powers of $v$ in row order are bounded by
\[
\begin{array}{c|rrrrrrr}
 m&\text{O}&\text{slow O}&\text{F}&\text{OO}&\text{OF}&
 \text{FF, ext.}&\text{FF, tgt.}\\\hline
 3&-.038&-.088&-.088&-.948&-.948&-.438&-.948\\
 4&-.194&-.054&-.034&-1.934&-1.934&-.204&-.734
\end{array}
\]
Indeed \eqref{eq:inner} contributes exponents $-10.988+4z$ and
$-16.994+4z$, respectively. Thus slow O costs at most
$v^{-.088}$ and $v^{-.054}$ up to logs. The single F exponents are $-2+3\eps+z+3b$ and
$-4+6\eps+3z+4b$, maximized at an endpoint of the $z$ interval.
The tests use continuous comparison data on each outgoing cone,
so the windows are measurable. Equation~\eqref{eq:occ} gives the
lemma, including dyadic summability since a fixed negative power
remains even after taking square roots.
\end{proof}

\section{Visits}\label{sec:visits}
We apply the tests of Section~\ref{sec:proof} to orbits with
$t_+\le T$, with exceptions measured in the initial box.
\begin{lemma}[Visits]\label{lem:visits}
On the finite-ending orbits under consideration, outside the exceptions,
the procedure reaches an energy stop after $O(1+Tv/s)$ disjoint visits.
Throughout each visit $Q\ge q$, $|\Lambda|\lesssim\lambda$,
the outer positions and velocities are $O(v)$, and $|p|\lesssim v$
where $S\ge h$. Write $H^*$ for the total energy minus the kinetic
energy of the outer points and their mutual potential, treating the triple
as one mass at $\cm$. The sum over visits of the variations of $H^*/v^2$
is $o(1)$.
\end{lemma}
\begin{proof}
This lemma is proved by hand and is not machine-checked in this paper.
All the rates below are counted
once over the horizon, with fixed enlarged constants for the bounds
being tested. In particular the exceptional volumes are independent
of how many times the tests restart.

\subsection{Finding an isolated triple}
At a triple stop $S=h$ we may require $Q\ge4q$. Otherwise during the
preceding $\delta_0v^{-3}$ we have $S\lesssim h$, $Q\lesssim q$ by
the displacement estimate. This interval fits because initially all
triples are bounded away from zero and at each restart the old triple
has $S=2s$ and every other triple has diameter $\gtrsim q$.

Count this window with rate $Cv^3$. With no tight pair crossing the
triple boundary, take a tight internal pair if present, otherwise
a closest pair. With a crossing pair take it first and another member
of the original triple next, using that member's pair center if
necessary. These choices give a first pair and a second relative
vector of lengths $O(h)$, using centers after grouping. The first
costs $v^{-d-2+d\eps}$ by \eqref{eq:shell} if tight, or by the
$O(v^{d-2})$ momentum shell and $h$ ball otherwise. The next costs
$v^{-d+d\eps}$ by the center speed bound. All grouped internal spins
and the spins of these two vectors are $O(\lambda)$.
Without further tight pairs a remaining relative vector is $O(q)$,
using the remaining original triple member in the crossing case.
Thus the bound including the rate is
\[
 \cost v^3 v^{-d-2+d\eps}v^{-d+d\eps}v^{m^2}q^m
\]
by \eqref{eq:qr}, with exponents at most $-.060$ and $-.066$
for six and seven bodies. With any additional tight pair instead
multiply the first three factors by $v^{-d}v^{m(m-1)}$, using the
extra internal vector and then unrestricted centers. This is smaller.
By \eqref{eq:occ} such a stop is exceptional. Also at $h$ we have
$|\Lambda|\lesssim\lambda$ by the same velocity bounds.

Go back until $S=2s$ or $Q=q$, then consider the forward continuation
from $h$ subject to the same boundaries. In the forward direction impose
a cap $Bv$ on outer speeds, twice an available bound at $h$, and
$Dv$ on $|p|$ whenever $S\ge h$, with $D$ sufficiently large depending
on $B$. Positions stay $O(v)$ by integration. Impose a spin cap
$C_1\lambda$ more than twice the bound at $h$ in both directions.
We show that the first boundary reached in each direction is $S=2s$
and none of these caps fails. Bounds used on the incoming part follow
from the pre-test estimates except for the spin cap and $Q$ boundary.
At the previous restart a different triple cannot be this small, so
running backwards indeed reaches a boundary.

\subsection{Rates for the outer motion and spin}
Let $H_C$ be the internal energy of the triple. By the outer bounds
and $S\ll Q$ we have
\[
 |H_C|\lesssim_B v^2,\qquad H^*-H_C=O(S^2Q^{-3}).
\]
The acceleration of each outer point is $O(Q^{-2})$. Differentiate
$H^*$ by its outer formula to get $|\dot H^*|/v^2\lesssim_B Q^{-2}/v$.
This avoids differentiating a potential along an arbitrarily fast
internal motion. Subtracting the common acceleration at $\cm$ gives
$|\dot\Lambda|\lesssim S^2Q^{-3}$. We need the following three rates,
up to fixed multipliers,
\[
 \frac{Q^{-2}}v,\qquad
 \frac{S^2Q^{-3}}\lambda,\qquad
 \frac vq\,{\bf1}_{q\le Q\le 2q}.
\]
Use the spin rate only on the band $C_1\lambda/2\le|\Lambda|\le C_1\lambda$.
Crossing this band, or going from $2q$ to $q$, requires a fixed payment
since $|\dot Q|\lesssim v$ almost everywhere. The first rate controls
both the outer speed changes divided by $v$ and the required variation.
Above $Q=1$ it is uniformly small.

For $S\le h$ use no internal speed cap. At fixed positions and outer
momenta the shell for all $2d$ internal momentum coordinates has volume
$O(|x|^{-(d-1)})$ by total energy and the closest-pair choice.
On a dyadic $S$ shell this gives $O(S^{d+1})$ after position integration.
Multiply by $Cv^{m^2}U^m$ on $Q\asymp U$ using \eqref{eq:qr} and
the spin cap. The three costs summed down to zero are at most,
up to logs,
\[
 h^{d+1} v^{m^2-1},\qquad
 h^{d+3} v^{m^2+m-3}/\lambda,\qquad
 h^{d+1} v^{m^2+1}q^{m-1}.
\]
All tend to zero.

For $h\le S\le2s$ set $w=\max(S^{-1/2},|p|)$ and $W$ the maximum
of $w$ and the norms of the outer Jacobi momenta. Then $W\lesssim v$.
Energy gives $|p_x|\lesssim |x|^{-1/2}$ and $|x|\lesssim W^{-2}$
since $S\ll Q$ and $|x|\lesssim S$. The outer diameter is $O(W)$
by $I\lesssim1+|I'|$ and $|I'|\lesssim1+W\sqrt I$.
The inner volume on dyadic shells at fixed outer variables is
\begin{equation}\label{eq:spin}
 \lesssim W^{-d-2} S w \lambda^{d-1}.
\end{equation}
Indeed fix $x,y$ and the radial component of $p$ along $y$.
Contract $\Lambda$ with $y/|y|$ to express transverse $p$ as a
linear function of $p_x$ plus an error in a ball of radius $C\lambda/S$.
At fixed error the kinetic form in $p_x$ has uniformly positive
Hessian and nonnegative minimum. Its bounded-width energy shell
has volume $O(|x|^{-(d-2)/2})$. Integrate $x$ to $CW^{-2}$, then
the error, radial momentum and $y$, giving \eqref{eq:spin}.

The outer factor is $CW^{m^2}U^m$. For six bodies bound $W^{7-d}$
by $Cv^3$ and $\lambda^{d-1}$ by $\lambda^3$. The three costs are
bounded up to logs by
\[
 v^2 s v\lambda^3,\qquad v^3 s^3 v\lambda^2,\qquad
 v^4 s v\lambda^3 q^2 ,
\]
all negligible. For seven bodies the combined volume is at most
$Cv^7 S w\lambda^6 U^4$. Charge acceleration only up to $Q=v^{-.40}$
and use the uniform bound $O(v^{-.20})$ above it. The acceleration
and $Q$ crossing costs are at most
$v^6 s v\lambda^6 v^{-.80}$ and $v^8 s v\lambda^6 q^3$ up to logs.
Both tend to zero.

\subsection{The seven-body torque}
The spin rate costs at most $Cv^7\lambda^5 S^3 w U$ per shell.
Where $|p|\le C_0\max(S^{-1/2},v^{.40})$, for a large fixed $C_0$,
use this up to $U=v^{-.15}$. Since $s^{-1/2}\le v^{.40}$, the
exponent is at most $2+5\eps-2.37+.40-.15<0$. Above this cutoff
the rate itself is $O(v^{1-\eps-1.58+.45})=o(1)$.

Elsewhere $w\asymp v^z$, $.40\le z\le1$. Put $K=z-.32$ and use
the volume bound up to $U=v^{-K}$, giving exponent at most
$2+5\eps-2.37+z-K<0$. For larger $Q$ the time in such a fast $S,w$
shell on any single visit, even truncated at a cap, is $O(S/w)$.
Consequently the normalized spin change there on that visit is
bounded up to logs by
\[
 C v^{1-\eps-2.37-z+3K}=o(1).
\]
Only the exclusion of a first spin failure uses this last estimate.
No summation over visits is needed.

To prove the time bound, start at any fast point in the shell, in
the direction in which $|y|$ is initially nondecreasing. Total energy
forces $|x|\lesssim w^{-2}$ since $w^2\ge C_0^2/S$ and $S\ll Q$.
While $|p|$ stays within a factor two, the same pair persists,
$|\dot p|\lesssim |y|^{-2}$ and $(|y|^2)''\gtrsim w^2$. Indeed
$|y|$ cannot decrease by this convexity estimate and the other two
distances stay comparable to it, closing the size bound by energy.
Convexity gives time $O(b/w)$ in $|y|\asymp b$, so the total
momentum change is $O(1/(Sw))$ by geometric summation. Large $C_0$
closes continuation to the visit boundary in that direction, without
using a cap on $p$ below $h$. For each direction the intervals from
all such starting points to that boundary are nested. Taking their
union proves the bound, also on either part separated by the first
$h$ crossing.

\subsection{A possible ejection at higher speed}
The preceding bounds and \eqref{eq:occ}, applied up to any first
failure, exclude the outer, spin and $Q$ failures and give the
variation assertion over all disjoint visits. We must still handle
$|p|$ coming out of $S<h$ at a speed with no a priori upper bound.

For $S\ge h$ and $|p|\ge Dv/2$, $|H_C|\lesssim_B v^2$ forces
$e\le-c|p|^2$ for large $D$. The pair is unique and
$|\dot p|\lesssim S^{-2}$, $(|y|^2)''\gtrsim |p|^2$ since
$1/h=o(v^2)$. The same convexity argument, splitting at the minimum
of $|y|$ if necessary, bounds the change in $p$ by $O(1/(hv))=o(v)$.
At a closest-pair tie all speeds in the triple frame are $O_B(v)$
here by energy. Thus a first cap failure requires an outward crossing
of $h$ with $|p|\ge Dv/2$.

Choose $V=2^j v$, $j\ge0$, comparable to that speed. We show that
a full outgoing crossing of $[s(V),2s(V)]$, $s(V)=V^{-a}$, occurs
with the hypotheses of Lemma~\ref{lem:flight} at scale $V$.
Continue the fast description backwards to $S=A/V^2$ and, if
necessary, forwards to $2s(V)$, with $A$ large and fixed. While
$|p|$ stays within a factor two of its crossing value and $S\ge A/V^2$,
the pair size is $O(V^{-2})$, so the pair stays unique, $|y|\asymp S$,
$|\dot p|\lesssim S^{-2}$ and $(|y|^2)''\gtrsim V^2$. On any closed
interval of this continuation let $t_0$ minimize $|y|$. Then
$|y(t)|^2\ge |y(t_0)|^2+cV^2(t-t_0)^2$, even for a minimum at an
endpoint. On each side of $t_0$ a shell $r\le |y|\le 2r$ therefore
takes at most $Cr/V$ time and contributes at most $C/(rV)$ impulse.
Summing both legs over dyadic $r\gtrsim A/V^2$ gives $O(V/A)$,
improving the speed bound for large $A$.

Thus even if $|y|$ turns and increases as we go backwards, we can
continue through any earlier $h$ crossings until $S=A/V^2$ or the
visit entrance. Without a lower hit we would reach the entrance with
$|p|\ge Dv/4$, above the ordinary bound by the choice of $D$.
At the last lower hit before the outward $h$ crossing, energy gives
$|\Lambda|=O_A(1/V)$. Since $A/V^2\ll s(V)$, if $2s(V)\le h$ the
whole slab has already been traversed between these two times.

If the slab is still incomplete at the $h$ crossing, continue
independently of the cap on $p$ for time at most $C s(V)/V$. The outer points
move $O(vs(V)/V)=o(q)$ and change speed by $O(q^{-2}s(V)/V)=o(v)$
by continuation with $Q\ge q/2>V^{-\gamma}$ for large $D$. Thus
the bound on $H_C$ holds with fixed slack. Convexity forces the upper
radius to be reached within this time, since $|y|^2$ has positive
derivative at the $h$ crossing (its value there exceeds that at
the last lower hit since $A/V^2\ll h$) and cannot stay $O(s(V)^2)$ longer.
An earlier finite endpoint under these bounds is a bounded binary
ending for fixed $v,V$, already discarded.

Up to first completion of the slab after the lower point, convexity
bounds elapsed time by $O(s(V)/V)$. Torque adds at most
$O(s(V)^3/(Vq^3))=O(1/V)$. Hence on the slab $|y\wedge p|=O_A(1/V)$,
so $|\dot S|\asymp V$ and the crossing is outward. The binary energy
is $\le-cV^2$ and all outer bounds hold at scale $V$. The integral
of \eqref{eq:rate} there is bounded below by a fixed positive constant.
The summable estimate of Lemma~\ref{lem:flight} excludes all such
failures, even for unbounded $V/v$.

\subsection{Completing the procedure}
For fixed $v$ an endpoint inside a visit with $\liminf S=0$ is
exceptional. On $S\asymp \xi$ use the crossing rate
$C|x|^{-1/2}/\xi$ by energy. The full internal shell integral above
with this weight costs $O_v(\xi^{d+1-3/2})$ with bounded outer volume.
Let $\xi\to0$ in \eqref{eq:occ}. If $S\ge\sigma>0$ on a final tail,
take a pair distance threshold small compared with $\sigma,q$.
On each component below threshold all other distances are bounded
below. At entry the speeds are bounded by energy, or by the initial
tail state. The third relative acceleration is bounded, so its speed
stays bounded and $H_C$ gives bounded binary energy, uniformly over
these components. The shell argument of Appendix~\ref{sec:tools}
applies on countably many bounds.

Each visit thus exits, and a restart cannot overlap the previous
visit by the separation at exit. Each incoming crossing from $2s$
to $s$ takes time $\gtrsim s/v$ by $S\dot S=x\cdot p_x+y\cdot p$
and the incoming bounds. There are only $O(1+Tv/s)$ visits.
A last ordinary interval ending without either test firing is null
by Appendix~\ref{sec:tools}. This proves the visit estimate.
\end{proof}

\section{Six bodies in dimensions six through nine}\label{sec:high}

Here we can count arrivals. We need neither the averaging of
Appendix~\ref{sec:bind} nor the departure estimate. We keep the
notation for a triple, the initial box and the horizon $T$, and use
the occupation, grouping and volume bounds in Appendix~\ref{sec:tools}.
The stopping rule and backward comparison follow the five-body
preprint submitted by Tanaka.
The key change is to count just the net work during an isolated visit.

\subsection{The first stop}
Stop at the first time $t_*$ when a pair energy reaches $-v^2$ or
a triple has diameter $A\ell$, where $\ell=v^{-2}$ and $A$ is a
sufficiently large fixed constant. A finite ending before a stop has
measure zero by Appendix~\ref{sec:tools}. Take $A>100$ and large enough
for the mass-dependent bounds below. Thus even pairs within $41\ell$
are disjoint before the stop, as needed for the displacement estimate.
Set
\[
 Q_0=v^{1/8},\qquad s_0=v^{-1/4}.
\]
Here $J$ denotes a visit interval and $H$ the internal energy of
the triple. A visit now means a component of $S\le s_0$, $Q\ge Q_0$
in $[0,t_*]$.
It cannot start at zero. Fix a large constant $L$ for the passage
estimate below, then a much larger $K$.

For a pair stop let $a$ be the last time before $t_*$ when the
stopping pair has energy $-v^2/2$. Call $[a,t_*]$ the hard interval.
The pair has size $O(\ell)$ and the distances $D_j=|y_j|$ of the other
bodies from its center are at least $A\ell/2$. Let $B_j$ be the
potential of body $j$ with this pair minus that with its mass at the
center. Cancellation of first moments and the pair equation give
\[
 F=e+\sum_jB_j,\qquad
 \dot F=\sum_j\nabla_{y_j}B_j\cdot\dot y_j,\qquad
 |B_j|+D_j|\nabla_{y_j}B_j|\lesssim |x|^2D_j^{-3}.
\]
Thus $|\Delta F|\ge v^2/4$ for $A$ large. To bound the integral of
$|\dot F|/v^2$ count each term separately, writing $D=D_j$.

If another tight pair occurs, use \eqref{eq:shell} for the first
pair and $v^{-d}$ for each further one, retaining the velocity
weight for a possible partner of $j$. Grouping gives a rate
$Cv^{-5}D^{-4}$ after extracting that weight. Among the centers use
the vector from the first center to the group of $j$, of length
$O(D)$, as the last relative vector. There are at most two other
vectors. By \eqref{eq:qr} the volume for all centers is at most
$Cv^6\min((Dv)^d,(Dv)^3)$ (for fewer vectors use the same bound
by the two ranges of $Dv$). Thus at $D$ of orders $\ell,1/v,v$
the integrated rate has powers at most $7-3d,3-2d,1-2d$ respectively.
Interpolation on dyadic shells suffices.

Without another tight pair the terms with $D\ge Kv^{-5/4}$ integrate
in time to $O(TK^{-4})$. For smaller $D$ take the triple including
$j$. If $Q\le 2Q_0$, its three outer vectors contribute at most
$Cv^6(Q_0v)^3$ by \eqref{eq:qr}. For $D=v^{-u}$, multiplying by
$v^{-d-2}(Dv)^dv^{-5}D^{-4}$ gives power
$19/8-(d-4)u\le-1/8$ for $5/4\le u\le2$, up to constants.
All these phase integrals with negative powers are negligible by
\eqref{eq:occ}.

The remaining near times lie in visits $J$ with $S<s_0/2$, $Q>2Q_0$
at some time of $[a,t_*]$. Retain the visits containing such a near
time. Those for different third bodies are disjoint since the fourth
body would be too close. By absolute continuity, for
\[
 \phi_J=\min(1,v^{-2}|\Delta_{J\cap[a,t_*]} F|)
 \quad\text{we have}\quad \sum_J\phi_J\ge c>0
\]
off sets of vanishing volume. Indeed the absolute work on the
complement costs less than $1/16$ in these units for $K$ large.

For a triple stop the last $\delta_0v^{-3}$ units of time have
diameter $O(\ell)$ for that triple, by the displacement bound.
Use the same counts at $D\lesssim\ell$ with rate $v^3$ and the
closest pair first. Even without a tight pair the first position
ball and momentum shell cost $O(\ell^d v^{d-2})=O(v^{-d-2})$,
and the second vector costs $O((\ell v)^d)$. If a tight pair crosses the triple boundary,
use it first and another triple member second. A fourth body is
then within $O(\ell)$, so either the extra-pair or the $Q\le2Q_0$
estimate applies. An internal tight pair is unique by the diameter
lower bound. Thus outside negligible sets there is a time with the
original triple isolated, $Q>2Q_0$, and $|\Lambda|\lesssim v^{-1}$
by the grouping bounds. Retain this visit with $\phi_J=1$.

\subsection{Passage with a bound pair}
During a visit write $D=|y|$ and let $W$ be the maximum of $1$,
$D^{-1/2}$, $|p|$ and the outer speeds. If $R$ is the diameter of
the four outer points, then
\[
 |x|\lesssim W^{-2},\quad |x||p_x|\lesssim W^{-1},\quad
 Q_0\le R\lesssim W\lesssim v .
\]
Indeed energy gives $W^2+|p_x|^2\lesssim1/|x|$, grouping bounds
$W$, and $R^2\lesssim I\lesssim 1+|I'|\lesssim 1+(1+R)W$
as in Appendix~\ref{sec:tools}. The internal energy $H$ of the
triple changes by $O(1)$, and $\Lambda$ by $O(v^{-7/8})$.
The external torque is $O(s_0^2Q_0^{-3})$. Adding the external tidal
potential of that order to $H$ leaves a derivative
$O(s_0^2Q_0^{-4}W)$, by the same cancellation as for $F$.

At a chosen time suppose the closest pair has size at most $b$ and
$e\le-c/b$. Write $M$ for the product of its total mass and the
third mass. At this time put
\[
 E=\frac{|p|^2}{2\mu_y}-\frac M D,\quad
 \lambda=|\Lambda|,\quad
 D_* = c_0\min(\lambda^2,\lambda/\sqrt{E_+}),
\]
with $E_+=\max(E,0)$, division by zero giving infinity and $c_0$
small. Suppose
\[
 Lv^{-7/8}\le\lambda\le1,\quad Lb\le D_*,\qquad
 E\ge L\max(1,b^2D_*^{-3}).
\]
Then the pair persists through the visit, $e,E$ stay within a factor
two of their chosen values and the variation of $F$ is $O(b^2D_*^{-3})$.

Indeed, continue both ways while the factors hold. The pair has
size $O(b)$ and spin $O(\sqrt b)$ by its energy, so
$\lambda/2\le|y\wedge p|\le2\lambda$. Hence
$\lambda\lesssim D\sqrt E+\sqrt D$, giving $D\ge D_*$ and preserving
the closest pair. In the equation for $y$ the Kepler error is
$O(b^2D^{-4}+DQ_0^{-3})$, so
\[
 (D^2/2)''\ge c(E+1/D)-C(b^2D^{-3}+D^2Q_0^{-3})
 \ge c'(E+1/D).
\]
For $r=2^jD_*$ the sublevel $D\le2r$ thus lasts at most
$Cr/\sqrt{E+1/r}$, and on $r\le D\le2r$ the speed is
$O(\sqrt{E+1/r})$. Summing gives $\int D^{-4}|\dot y|\dd t\lesssim
D_*^{-3}$. Exterior terms in the variation of $F$ cost
$O(b^2Q_0^{-4}v)=O(b^2v^{1/2})$ since the centers have speed $O(v)$.
This suffices as $D_*\lesssim s_0$. The same bound $Cb^2D_*^{-3}$
for the change in $e$ follows by bounding the corrections themselves.
It is small compared with both $1/b$ and $E$. Finally
$E=H-F+B_{\rm ext}$ where $B_{\rm ext}$ sums the three exterior
corrections, of order $O(b^2Q_0^{-3})$. The drift bound for $H$ closes
the continuation for large $L$.

\subsection{How much a visit contributes}
Call a visit small-spin (X1) if $|\Lambda|\le2Kv^{-7/8}$ throughout.
This includes the triple stop. Otherwise the spin norm stays comparable
within a factor two to $\lambda$ at any one time and is at least
$Kv^{-7/8}$. On the hard interval the bound pair is closest, and a
near time gives $\lambda\lesssim_K v^{-1/4}$ from $D|p|+O(v^{-1})$.
Both $\lambda^2$ and $\lambda/v$ dominate $\ell$.

After assigning X1, call a remaining retained visit $J$ a passage
(P) if at any time of $J\cap[a,t_*]$ we have
$E\ge K\max(1,v^{-4}D_*^{-3})$. Use the preceding
argument with $b=C\ell$, choosing $K$ large enough for all comparison
constants. Then $\phi_J\lesssim(v^2D_*)^{-3}$.

In the remaining class (X2), $\lambda\sqrt{E_+}\le1$ on that intersection.
Otherwise the failed passage test gives $E<K$ or
$\sqrt E\gtrsim_K v^4\lambda^3$, impossible by $\lambda\lesssim_K
v^{-1/4}$ in the first case and $\sqrt E\lesssim v$,
$\lambda\ge Kv^{-7/8}$ in the second. Consequently
\[
 -C\lambda^{-2}\le c\lambda^2/D^2-M/D\le E
 \lesssim_K 1+v^{-4}\lambda^{-6}\lesssim_K\lambda^{-2}.
\]
The lower bound uses $|y\wedge p|\ge\lambda/2$. Thus $F=H-E+B_{\rm ext}$
gives $\phi_J\lesssim_K(v\lambda)^{-2}$. At a near time the angular
bound $\lambda\lesssim_K D(\lambda^{-2}+1/D)^{1/2}$ implies
$\lambda\lesssim_K v^{-5/8}$.

\subsection{Counting entries}
Each visit starting at $Q=Q_0$ crosses $Q_0\le Q\le2Q_0$ with
$|\dot Q|\lesssim W$ almost everywhere. Use rate $CW/Q_0$ times
an upper bound $U$ on $\phi_J$. In classes X1, X2, P respectively use
$1,C_K(v\lambda)^{-2},C(v\lambda)^{-3}$ since $D_*\gtrsim\lambda/v$
in P.

Otherwise $S$ descends across $s_0/2\le S\le s_0$. Here
$w=\max(|p|,s_0^{-1/2})$ gives $|\dot S|\lesssim w$ since
$W\gtrsim s_0^{-1/2}$. One dyadic $w$ accounts for at least
$cs_0/\log v$ of the descent. Discard visits with
$\phi_J\le c_1|J|$, losing at most $c_1T$ for small fixed $c_1$.
Use rate $CwU/s_0$ on the descending slab with
$U\ge cs_0/(w\log v)$. Keep the same $U$ for X1 and X2. For P use
\[
 W\asymp v,\qquad U=C(v^2\min(\lambda^2,\lambda/w))^{-3}
\]
by persistence of the energies and $\sqrt E\lesssim w$ there.
Cap every $U$ at one. In X2 impose on this slab
\[
 \lambda\lesssim_K W^{-1}\quad\text{or}\quad
 w\lesssim_K s_0^{-1/2}+W^{-2}\lambda^{-3}.
\]
Indeed if both fail by large factors, $E\asymp w^2$ and $e\le-cW^2$
by energy. Then $D_*\gg W^{-2}$ in the sense of a large constant
factor. Also $E$ exceeds any required fixed multiple of
$1+W^{-4}D_*^{-3}$, since for $D_*=c_0\lambda^2$ this follows
from the second failure, and otherwise $W^{-4}\lambda^{-3}\sqrt E$
is small by the first. Passage with $b=CW^{-2}$ thus persists
to the hard interval. The same pair is closest there, with
$-e\asymp v^2$ there and $-e\asymp W^2$ at the slab. Indeed $-e$ at the slab is the kinetic
energy outside the pair's internal motion up to $O(1/D+1/Q_0)$,
and $W^2\gtrsim w^2\gg 1/D$ in this case. Thus $W\asymp v$.
Since $E$ and $\lambda$ change by at most fixed factors, so does
$D_*$. Taking the failure factors large compared with $K$ now gives
class P, a contradiction.

Use these rates summed over all possible labels and dyadic scales,
with local spin norm for $\lambda$ (only the upper cutoff for X1).
For $|p|\ge Ks_0^{-1/2}$ further restrict the descending slab to
the union of the two state conditions below. These are Borel tests,
independent of a choice of history. The integral pays at least
$c\phi_J/\log v$ on every retained visit.

\subsection{Backward comparison and volume}
Freeze $W,w$ at a fast slab state, and put $h_* = C\max(\lambda,W^{-1})$,
using the X1 cutoff if necessary. Then $|y\wedge p|\le h_*$,
$h_*/(s_0w)\lesssim1/K$ and $|x\cdot p_x|\lesssim W^{-1}$.
Thus descent implies $y\cdot p\le-cs_0 w$, and $e\le-cW^2$.
Trace the pair center, third body and three exterior bodies back
until a distance other than $D$ among these five reaches one, or
time zero. At backward time $u$, $D\ge c(s_0+wu)$ and the pair
remains bound with $e\le-c'W^2$. Indeed under these bounds the mutual
impulse is $O(1/(s_0w))=O(w/K^2)$ and all other accelerations of
centers are bounded. Integrating
$|\dot e|\lesssim W^{-1}(D^{-3}+1)$ costs at most
$CW^{-1}(s_0^{-2}/w+1)\lesssim W^2/K$. These improvements continue
the bounds by projection on the initial separating direction.
Time zero is impossible by bounded initial velocities.

Write $\tau_0=1+1/(s_0w)\lesssim Q_0/K$. There are two possibilities.
\begin{itemize}
\item[(O)] Two exterior bodies approach. At the slab their relative
wedge is $O(W)$, since it is so at approach, mutual torque vanishes,
and the lever arm is $O(W)$ under bounded other accelerations.
By \eqref{eq:single} with cap $W$, $m=3$, length and wedge $O(W)$,
outer volume is $\cost W^{10}$ instead of $O(W^{12})$.
\item[(F)] An exterior body approaches the third body or pair center.
Let $X$ be its position from $\cm$. Its relative velocity to the
target is $u_0+\theta p$ with $u_0$ fixed by outer data, $\theta\ne0$.
Straight line comparison gives $|X-\tau(u_0+\theta p)|\lesssim\tau_0$
for some $\tau\gtrsim |X|/W$ since $|X|\ge Q_0$. Hence $p$ lies
within $CW\tau_0/|X|$ of a fixed line. At $|X|\asymp R_0$ the outer
volume is $O(W^9R_0^3)$ by \eqref{eq:qr}. The momentum volume is at
most $Cw\min(w,W\tau_0/R_0)^{d-1}$. As $d-1\ge3$, the combined
saving over $W^{12}w^d$ is a factor $(w/\tau_0)^3$ up to constants.
\end{itemize}

For these comparisons at fixed $p$ the remaining inner volume is
$\lesssim W^{-d-2}s_0(h_*/w)^{d-1}$ by \eqref{eq:shell} at scale
$W$ and the wedge bound on $y$. A direct alternative, for
$D\le D_0$, $|p|\le w$, $|\Lambda|\lesssim\lambda$, gives inner
volume including $p$ at most
\[
 C W^{-d-2}D_0 w\lambda^{d-1}.
\]
Indeed fix $x,y$ and the radial component of $p$. Contracting
$\Lambda$ with $y/D$ writes the transverse momentum as a linear
function of $p_x$ of bounded norm plus an error of size $C\lambda/D$.
At fixed error the kinetic energy is a positive quadratic in $p_x$
with uniformly bounded and coercive quadratic part. Completing the
square gives the shell bound $C|x|^{-(d-2)/2}$ since the available
kinetic energy is $O(1/|x|)$. Integrate $x$ to $CW^{-2}$ and use
$D^{d-1}\dd D$ to cancel the transverse denominator.

\subsection{Checking the powers}
Write $W=v^r,w=v^z,\lambda=v^{-k},U=v^{-f}$. Ignore constants and
logarithms temporarily. We have $1/8\le z\le r\le1$. The worst
dimension is six since the powers decrease with $d$. At $Q$ entry
use the direct estimate with $D_0\asymp s_0$, momentum cap $W$,
outer volume $CW^9Q_0^3$ and rate $CWU/Q_0$. This gives power
$3r-5k-f$. The pairs $(k,f)$ in X1, X2, P satisfy respectively
\[
 (7/8,0),\qquad k\in[5/8,7/8],\ f=2(1-k),\qquad
 k\in[1/4,7/8],\ f=3(1-k).
\]
Thus the power is at most $-1/2$.

At $S$ entry multiply the two inner estimates by the corresponding
outer volumes and $wU/s_0$. The direct and traced powers are
\[
 A_0=4r+2z-5k-f,\qquad
 A_1=4r+2z-5\min(k,r)-f-g,
\]
with $g=2r$ in O and $g=3z-3\max(0,1/4-z)$ in F.
Here $2z-g\le1/4$ in F. Slow states have $z=1/8$ and may use the F
formula since then $g=0$ and $A_0\le A_1$. We bound the smaller power.
Retention requires $f\le1/4+z$.

For X1 and X2 keep the same $k,f$ as at $Q$ entry. When $r\le k$,
$A_1\le-r-f$ in O and $A_1\le1/4-r-f$ in F. For X2 this suffices
since $f\ge1/4$. For X1 in F with $r<3/8$ use $A_0\le6r-35/8$.
When $r>k$ in X1, $A_1\le4+1/4-35/8$ in either case.

For X2 with $r>k$ the slab test requires $z\le\max(1/8,3k-2r)$.
In O, $A_1=2r+2z-3k-2$ is at most $1/4-3k$ at $z=1/8$ and at
most $3k-2r-2$ otherwise. In F for $z\le1/4$, retention gives
$k\ge7/8-z/2$, so $A_1\le1/8-5z/2$. Above $1/4$ use $3k\ge2r+z$
to get $A_1\le2r-2z-2$.

For P, $r=1$ and $f=6-3\max(2k,k+z)$. If $z\ge k$, retention
implies $3k+4z\ge23/4$, hence $k\ge7/12$. Then $A_1$ equals
$-4+5z-2k$ in O and $-2+2z-2k$ in F. If $z\le k$, retention gives
$z\ge23/4-6k\ge1/2$. The two powers become $-4+2z+k$ and
$-2-z+k$. All are strictly negative.

These inequalities hold on finitely many closed pieces, allowing
equality at the branch boundaries. Constants and logarithms perturb
constraints by $O(\log\log v/\log v)$, so by compactness a uniform
negative margin remains. Even summing all scales and multiplying by
$\log v$, the phase integrals tend to zero. By \eqref{eq:occ} this
excludes a positive volume of stops, as required.

\section{What the Lean proofs establish}\label{sec:lean}

Use positions and velocities throughout, with product Lebesgue measure.
For $M,T>0$ let $E(M,T)$ consist of initial states of norm at most $M$
(maximum over the position and velocity vectors) with initial distances
at least $1/M$ and no regular solution on $[0,T]$. Regular means
collision-free and satisfying the position and velocity equations,
with derivatives at both endpoints.

\begin{lemma}\label{lem:highlean}
For six bodies in $d\ge10$ with positive masses, the conclusion of
Theorem~\ref{thm:main} holds.
\end{lemma}
This uses the author's general exponent test \cite[Theorem 1]{G}
and time reversal. Section~\ref{sec:proof} gives a different proof.

For the first three premises below take $(N,d)=(6,4),(6,5),(7,7)$.
Use the scales of Section~\ref{sec:proof}. Write $B$ for the count there,
using $G(x)=\sigma((-.6-x)10/3)$ with Mathlib's smooth transition
$\sigma$ from zero to one on $[0,1]$. Write $H=H^*/v^2$ on a visit.

A visit with bound $C$ has $S=2s$ at entry and exit, $S\le h$ somewhere
strictly between, and throughout it $S\le2s$, $Q\ge q$, each component
of spin has absolute value at most $C\lambda$, and each outer position
and velocity (including the triple center) has norm at most $Cv$. When $S\ge h$ require $|p|\le Cv$
for every closest choice, allowing ties. A schedule with bounds $C,\eta$
is a regular solution from time zero to an energy stop by $T$
(some $e_{ij}\le-v^2$), with at most $C(1+Tv/s)$ ordered, nonoverlapping
such visits and summed variation of $H$ at most $\max(0,\eta)$.
On the closed intervening pieces, including initial and final pieces,
require all $e_{ij}\ge-v^2$ and all $S\ge h$, except on a final singleton
at the stop. These conditions do not require a first hit.

\begin{lemma}\label{lem:reduction}
\textbf{Four premises of the reduction.}
Assume the following four estimates for every fixed choice of positive
masses and every $M,T>0$ in their respective dimensions. In each of
(1)--(3), after fixing the indicated parameters (including $C$ in (2)
and $C,\eta$ in (3)), allow a separate exceptional set of volume tending
to zero and uniform errors tending to zero as $v\to\infty$. For all
sufficiently large $v$ the assertion must hold for every state in
$E(M,T)$ outside that set.

\textup{(1)} For some $C>0$ and $\eta(v)\to0$ there is a schedule with
bounds $C,\eta(v)$.

\textup{(2)} For every $C>0$, each schedule with bound $C$ and any variation
bound admits continuous replacements of $B$ on the individual closed
intervening pieces, including a possible final singleton.
The first starts at zero and the last finishes at least at one.
They have summed variation $o(1)$ and differ from $B$ at visit endpoints
by $O((v^2s)^{-3})$.

\textup{(3)} For each $C>0$ and each $\eta(v)\to0$, on every schedule with
these bounds there are nonnegative charges $f_i$ summing to $o(1)$.
With a uniform $K>0$, on each visit of duration $\ell_i$,
$\Delta B_i\le K(|\Delta H_i|+\ell_i v^{1.20}/(sv^2)+f_i)$,
where $\Delta$ denotes exit minus entry.

\textup{(4)} For six bodies in $6\le d\le9$, $E(M,T)$ has volume zero.

Then for six bodies in $d\ge4$ or seven in $d=7$, with any positive masses,
the conclusion of Theorem~\ref{thm:main} holds.
\end{lemma}
The reduction takes all four premises of \texttt{SixSeven.Estimates}.
Appendix~\ref{sec:low-lean} supplies (1) and (3).
They quantify over schedules and ties beyond the stopping rule.
The third includes summability, and the fourth assumes nullity in
a whole range. If nullity were known, $E(M,T)$ itself would serve
as each exceptional set.

Use the notation of Section~\ref{sec:proof}, allowing any ordering of
a triple when forming Jacobi coordinates. The formal calculations
use Euclidean spaces in $d\ge2$. For visit bounds keep the three
choices of $(N,d)$ above.

\begin{lemma}\label{lem:jacobi}
Let $d\ge2$ and $0<\alpha<2$, where $\alpha$ is the potential exponent.
For positive masses and arbitrary velocities in $\R^d$, replacing the
velocities of three distinct bodies by their common center-of-mass velocity decreases
kinetic energy by $|p_x|^2/(2\mu_x)+|p|^2/(2\mu_y)$.
\end{lemma}

In Lemma~\ref{lem:gain}, form the count $B$ of Section~\ref{sec:proof}
using the same $G$ that satisfies the Lipschitz bound with constant $L$.
For this algebraic estimate we follow Lean's convention that $1/r$
is zero at $r=0$, so the energies are defined even at coincident
positions. In \texttt{Common/Visits.lean} this convention removes
the internal pair potentials when the triple is collapsed to its
center in the computation of $H^*$. The equations of motion still
require distinct positions.

\begin{lemma}\label{lem:gain}
Take positive masses in $d\ge2$ with the Newtonian potential ($\alpha=1$).
Let $c>0$, $v>0$ and
assume the following scale bounds for every ordered triple and pair
(the last inequality includes $i=j$):
\[
 c\sqrt{\mu_x+4\mu_y}\le1,\qquad
 cs+2s(\mu_x^{-1/2}+\mu_y^{-1/2})\le q,\qquad
 cs\le q,\qquad 2m_i m_j/v^2<cs .
\]
Let $G$ be a smooth nonincreasing cutoff equal to one on $x\le-.9$
and zero on $x\ge-.6$, with $L\ge0$ and
$|G(x)-G(y)|\le L|x-y|$ for all $x,y$.
For positions $q_i(t)$ and velocities $u_i(t)$, consider
a visit with bound $C$ for three distinct bodies. If $\Delta B>0$, some closest exit pair of
the same triple has $e_{ij}<-.6v^2$ and, in that ordering,
\[
 \Delta B\le L\left(|\Delta H|+
 \frac{2(\sum_i m_i)^2/(cs)+|p_{\rm out}|^2/(2\mu_y)}{v^2}\right).
\]
\end{lemma}

\begin{lemma}\label{lem:tidal}
For positive masses in $d\ge2$ with the Newtonian potential ($\alpha=1$),
take $v>0$, $D>0$,
$i\ne j$ and put $R=2m_i m_j$. Assume $R/v^2\le D/2$.
Consider a regular solution on a set $I$ with positions $q_i(t)$
and velocities $u_i(t)$. At $t\in I$ suppose
$e_{ij}\le-v^2/2$ and $|y_k|\ge D$ for all other bodies, where
$g$ is the center of mass of $i,j$ and $y_k=q_k-g$. Let $F$ be $e_{ij}$ plus the pair's potential with those
bodies less the corresponding monopole potential, all divided by $v^2$.
Then $F$ is differentiable at $t$ and
\[
 |F'(t)|\le \frac{2304(m_i+m_j)R^2}{v^5D^4}
 \sum_{k\ne i,j}m_k\frac{|y_k'|}{v}.
\]
\end{lemma}

\begin{lemma}\label{lem:tidalsize}
For positive masses in $d\ge2$ with the Newtonian potential ($\alpha=1$),
take $v>0$, $D>0$,
$R=2m_i m_j$ and $R/v^2\le D/2$. For any positions $q_i$ and
velocities $u_i$ satisfying
$e_{ij}\le-v^2/2$ and $|y_k|\ge D$ for all other bodies,
\[
 |F-e_{ij}/v^2|\le
 \frac{320(m_i+m_j)R^2}{(v^2D)^3}\sum_{k\ne i,j}m_k .
\]
\end{lemma}
These last two estimates precede the averaging in Appendix~\ref{sec:bind}.

For Appendix~\ref{sec:bind} set $z=\log_v D$ and put
\[
 P(d,m,z)=-d-2-.95d+m(m-1)+\min((1+z)d,(1+z)m),
 \quad W=-5-4z,\quad J=2.95-3(2+z).
\]
\begin{lemma}\label{lem:shellsix}
For real $d\ge4$ and any real $z$,
$P(d,3,z)+W\le-4.80$ and $P(d,3,z)+J\le-3.85$.
\end{lemma}
\begin{lemma}\label{lem:shellseven}
For real $z\le1$, $P(7,4,z)+W\le-4.65$ and $P(7,4,z)+J\le-1.70$.
\end{lemma}
The second bound uses $D\le v$. A constant factor in this cutoff must
be handled separately.

For Appendix~\ref{sec:high}, let the exponents and the slack $\xi$ be
real. Condition X1 requires $k\ge7/8-\xi$ and $f\ge-\xi$.
Condition X2 requires $k\ge5/8-\xi$ and $f\ge2(1-k)-\xi$.
Condition P requires $k\ge1/4-\xi$ and $f\ge3(1-k)-\xi$.

\begin{lemma}\label{lem:qpower}
If $\xi\le.001$, $r\le1+\xi$ and one of the three conditions X1, X2 or P
holds, then $3r-5k-f\le-.49$.
\end{lemma}

For the next estimate retain X1. In X2 require also $k\le7/8+\xi$ and
either $r\le k+\xi$ or $z\le\max(1/8,3k-2r)+\xi$. Replace P by
\[
 r\ge1-\xi,\qquad k\le7/8+\xi,\qquad f\ge6-3\max(2k,k+z)-\xi.
\]

\begin{lemma}\label{lem:spower}
Suppose $0\le\xi$, $\xi\le.001$, $1/8-\xi\le z$, $z\le r+\xi$,
$r\le1+\xi$, $f\le1/4+z+\xi$ and one of the three modified conditions
holds. Assume one of the two savings
$g\ge2r-\xi$ or $g\ge3z-3\max(0,1/4-z)-\xi$. Then
\[
 \min(4r+2z-5k-f,\ 4r+2z-5\min(k,r)-f-g)\le-.10 .
\]
\end{lemma}
The inequalities assume the stated constraints. Deriving them from
the motion and proving the volume bounds remain part of the hand proof.

\section{Seven bodies in higher dimensions}\label{sec:seven-high}
\begin{proposition}\label{prop:seven-high}
For seven bodies with any fixed positive masses in each integer dimension
$d\ge8$, the equations of Theorem~\ref{thm:main} have a global
collision-free classical solution for Lebesgue almost every initial
position and velocity in $(\R^d)^7\times(\R^d)^7$.
\end{proposition}
\begin{proof}
This proposition is proved by hand and is not machine-checked in this paper.
For $8\le d\le11$ repeat the seven-body argument of
Section~\ref{sec:proof} with $m=4$ and $(\eps,a,\gamma)=(.001,.79,.77)$.
Fix the same compact box of collision-free states and horizon $T>0$.
Use the stopping rule, notation and convention for exceptional sets of that section,
allowing constants to depend on $d$. We prove the analogues of the
three estimates in the order needed. The departure estimate controls
fast ejections in the visit construction. The visit bounds then allow
the binding replacement. We use the arguments in
Appendices~\ref{sec:tools}--\ref{sec:visits} and the final summation in
Section~\ref{sec:proof}, with the changes below. All volume bounds allow
the logarithmic factors of Appendix~\ref{sec:tools}.

\emph{Relative coordinates.}
The grouping, displacement and virial arguments are independent of
dimension. Equation~\eqref{eq:shell} costs $O(v^{-d-2})$ for a first
tight pair and $O(v^{-d})$ for each further one, even with the indicated
speed weight on the latter. At fixed $v$ the binary endpoint bound
is $O_v(\xi^{(d-1)/2})$ after charging the crossing.
In the triangular
coordinates of Appendix~\ref{sec:tools}, for $k\le4$ the $d-k$ normal
directions remove $d-k$ powers of each $r_i$ from the density
$\prod_i r_i^{d-i}$. The in-span equations remove the remaining
$k-i$ powers. This holds also for translated angular bounds.
Dependent columns are null, and the flat bound $O(v^{20})$ for
four columns still permits the $v^{-60}$ exclusions. In \eqref{eq:qr}
use the power $d$ for $WU\le1$ and $k$ for $WU\ge1$.

\emph{Departures.}
Take the outgoing states and rate \eqref{eq:rate} of
Lemma~\ref{lem:flight}. The comparisons of
Appendix~\ref{sec:flight}.1--2 use norms, scalar products and wedge
bounds. Their exponents depend only on $m$, $a$, $\gamma$ and $\eps$. In particular $sw^2\gtrsim v^{.01}$ and the change
from $p$ to $p'$ still has a uniformly Lipschitz inverse.
In \eqref{eq:inner} each extra dimension gains $\lambda/v=v^{-1.999}$.
The shear at fixed $t'$ preserves the O wedges and velocities.
Its shift is $O(sv/w)=O(v^{-.19})$, so the slow O length cap becomes
$2v^{.42}$. The F wedge error is $O(v\lambda/w)=O(v^{-.399})$.
No shifted lower bound $q$ is needed. The common-exterior FF case
retains $|X|\ge1/2$ from the original distance of at least one.

Retain at most six powers of the minimum in \eqref{eq:F}, and at a common
target bound the intersection by the smaller fraction and hence
by the geometric mean, using three powers for each edge.
The normal factor in \eqref{eq:single} only decreases. For OO the
density after normal elimination is still $r_1^3r_2^2r_3$, and the
Hodge dual in the projection calculation is taken in the four-column
span. Thus the $m=4$ outer bounds in Appendix~\ref{sec:flight}.5
remain valid. Subtract $1.999(d-7)$ from each of the seven exponents
in its final $m=4$ row to account for \eqref{eq:inner}. In particular the
single F exponent is
$-4+.006+3z+4\max(.24,.93-z)-1.999(d-7)$.
The largest exponent is at most $-.034-1.999(d-7)$.
By \eqref{eq:occ} the integral is $o(1)$ outside an exceptional set
whose volume, even after the square root, is summable over the
scales $2^jv$, $j\ge0$, with sum $o(1)$.

\emph{Isolation.}
At a triple stop use the pre-test displacement bound to charge
time $\gtrsim v^{-3}$ for a failure of isolation, as in
Appendix~\ref{sec:visits}.1. In the window $S\lesssim h$, $Q\lesssim q$ of
Appendix~\ref{sec:visits}.1, group all disjoint tight pairs.
If one straddles the triple boundary, take its internal vector first
and the vector from its center to the group of another triple member
second. Use that group's center even if it is another straddling pair.
Otherwise take a tight pair inside the triple if present, or a closest
pair in it, and the third member relative to the pair center.
Both lengths are $O(h)$. The first costs at most $v^{-d-2+d\eps}$
by \eqref{eq:shell} or the bounded-width energy shell, and the
second $v^{-d+d\eps}$ by the center speed bound.
These two spins and all tight internal spins are $O(\lambda)$.
With no further tight pair there is a remaining vector of size $O(q)$,
from the last original triple member in the straddling case and from
the $Q$ condition otherwise. This gives $v^{16}q^4$ by \eqref{eq:qr}.
With any further tight pair use its internal vector and at most three
free center differences, giving at most $v^{-d}v^{12}$ instead.
Including the rate $v^3$, the two exponents are $13.92-1.998d$
and $13-2.998d$, both negative.

\emph{Visit rates.}
Use the caps and the first-failure argument of
Appendix~\ref{sec:visits}.1--2. For $S\le h$ the internal shell
costs $O(S^{d+1})$ without a speed cap. With the outer factor
$v^{16}U^4$ on $Q\asymp U$, the acceleration, torque and crossing
costs are bounded by
\[
 h^{d+1}v^{15},\qquad h^{d+3}v^{17}/\lambda,\qquad
 h^{d+1}v^{17}q^3.
\]
These have exponents $-2.991,-3.990,-3.301$ at $d=8$ and gain a
factor $h$ per extra dimension. For $h\le S\le2s$ multiply \eqref{eq:spin} by
$W^{16}U^4$ on $Q\asymp U$. Since $1\le W\lesssim v$, we have
\[
 W^{14-d}\lambda^{d-1}=W^6\lambda^7(\lambda/W)^{d-8}
 \lesssim v^6\lambda^7.
\]
Use $S\lesssim s$, $w\lesssim v$. For acceleration up to $Q=1$,
torque up to $Q\lesssim v$ and crossing at $Q\asymp q$, the respective
costs are bounded up to logs by
\[
 v^6\lambda^7 s v\,
 \left(v^{-1},\ s^2v/\lambda,\ vq^3\right).
\]
Their exponents are $-1.783,-.364,-2.093$. Above $Q=1$ the normalized
acceleration is uniformly $O(1/v)$. This dispenses with the torque
split of Appendix~\ref{sec:visits}.3. Integrate each restricted rate
once over the horizon by \eqref{eq:occ}. Thus outside the exceptions
we exclude these failures and obtain total variation $o(1)$ of
$H^*/v^2$ over disjoint visits up to any first speed failure.

\emph{Fast ejections.}
We detail the continuation in Appendix~\ref{sec:visits}.4. On a fast interval with $|p|\asymp V$,
$|H_C|\lesssim_B v^2$, $V/v$ sufficiently large and
$S\ge L$ with $LV^2$ large, the other two internal potentials are
$O(1/S)$. Thus $e\le-cV^2$, $|x|\lesssim V^{-2}$ and
$|x|/S\lesssim (LV^2)^{-1}$, so the pair stays unique.
Since $S\ll Q$,
$|\dot p|\lesssim S^{-2}$ and $(|y|^2)''\gtrsim V^2$.
The sublevel $|y|\le 2b$ in this interval has length $O(b/V)$
by convexity, even across the minimum. Summing the impulses on
$|y|\asymp b$ down to $b\gtrsim L$ gives $O(1/(LV))$.
This gives $o(v)$ at $L=h$, $V\asymp Dv$, and $O(V/A)$ at
$L=A/V^2$ for large fixed $A$, improving the
factor-two speed bound. A first failure thus requires
an outward $h$ crossing at speed comparable to $V=2^j v$ with $V/v$
large. Tracing back must reach $S=A/V^2$, since that speed is impossible
at entry. See Appendix~\ref{sec:visits}.4 for the position of the slab
relative to $h$. When needed, forward continuation with
$Q\ge q/2\ge V^{-\gamma}$ suffices, since $vs(V)/V=o(q)$ and
$q^{-2}s(V)/V=o(v)$. The binary endpoint exception again permits
this continuation. From the last lower
point to first attainment of $2s(V)$ the time is $O(s(V)/V)$, so the
torque adds $O(s(V)^3/(Vq^3))=O(1/V)$ to the initial $O_A(1/V)$
spin. Hence $|y\wedge p|\lesssim_A1/V=o(s(V)V)$ on the slab and
$\dot S\asymp V$ on its outward crossing. This meets the departure
conditions at scale $V$, with $e\le-cV^2$ for the pair. The rate
\eqref{eq:rate} at that scale is $\gtrsim V/s(V)$ for time
$\gtrsim s(V)/V$, excluded by the summable departure estimate.
The shrinking-triple cost in Appendix~\ref{sec:visits}.5 is
$O_v(\xi^{d-1/2})$, and the binary shell argument still applies.
The disjoint incoming crossings still take time $\gtrsim s/v$ each.
Thus there are $O(1+Tv/s)$ visits and the procedure reaches a pair
stop, with all the bounds of Lemma~\ref{lem:visits}.

\emph{Binding.}
The regularization in Appendix~\ref{sec:bind} uses the same pole
formulas and period $2\pi$ on the unit sphere $S^d\subset\R^{d+1}$.
Take $n>3000$ in \eqref{eq:avg}. For $D=v^t$, $-2\le t\le1$ up to
constant factors, the weighted volume exponent in
Appendix~\ref{sec:bind}.2 is
\[
 10-1.95d+\min\{d(1+t),4(1+t)\}.
\]
Indeed the factors are $v^{-d-2}$, $(v u_0)^d$ and
\eqref{eq:qr} with $W\asymp v$, $U$ there replaced by $D$.
Choose the short differences as in Appendix~\ref{sec:bind}.2, using the
nearest particle itself when $U$ is much larger than $D$.
A further tight pair costs $O(v^{-d})$ even with the speed weight
and leaves at most three unrestricted columns. One may then discard
the $D$ restriction since $v^{-d}\lesssim\min\{(vD)^d,(vD)^4\}$.
Adding $-5-4t$ for $F$ or $-3.05-3t$ for the cutoff gives maxima
$-6.60$ and $-3.65$ at $d=8$, by testing $t=-2,-1,1$.
Both decrease with $d$.
The integral of $\psi/r$ in Appendix~\ref{sec:bind}.2 is bounded
by $O(T+(1+Tv/s)v^{-3})$ in physical time. Thus the remaining rate
costs $O(v^{3-n\eps})=o(1)$. The endpoint and stop values are as in
Lemma~\ref{lem:binding} since $D\gtrsim s$ for contributing pairs
at visit endpoints.

\emph{Summation.}
For a positive exit cutoff the energy identity in Section~\ref{sec:proof}
again gives \eqref{eq:increase}. For $|p_{\rm out}|\le v^{.40}$ the
last crossing takes time $\gtrsim s/v^{.40}$, giving total cost
$O(Tv^{1.20}/(sv^2))=O(Tv^{-.01})$ apart from the variation.
For faster exits $s^{-1}=o(|p_{\rm out}|^2)$ and the backward
comparison there keeps $|p|\asymp|p_{\rm out}|$ and $e\le-.3v^2$
through the last crossing. The disjoint integrals of \eqref{eq:rate}
therefore pay for all fast exits. Their sum, the variation and the
endpoint errors $O((1+Tv/s)(v^2s)^{-3})$ are all $o(1)$.
This contradicts an increase from zero to at least one. Since the
discarded volume tends to zero, finite forward lifetime at most $T$
is null in the box. Countable exhaustion and velocity reversal give
the assertion for $8\le d\le11$.

\emph{Dimensions twelve and above.}
For $d\ge12$ apply the rank argument of Albouy and Dullin \cite{AD}
as in Section~\ref{sec:proof}. The conserved relative angular momentum
is a sum of six Jacobi wedges. Its rank is twelve almost everywhere
by polynomial minors, taking the six positions and six momenta along
twelve distinct axes. If the least distance tends to zero along a
sequence, pass to a fixed closest pair and use it as first coordinate.
At distance $r$ the potential has magnitude $O(1/r)$, so by energy
conservation its momentum is $O(r^{-1/2})$ and its wedge is $O(\sqrt r)$.
The remaining five wedges have sum of rank at most ten, a closed
condition, contradicting rank twelve. Thus all distances stay bounded
below and speeds stay bounded, giving continuation in both directions.
The initial collision diagonals are themselves null.
\end{proof}

\section{A Lean proof for seven bodies from dimension ten}\label{sec:seven-rank}

\begin{lemma}\label{lem:seven-rank}
Fix an integer $d\ge10$ and seven positive masses. For Lebesgue almost
every initial position and velocity in $(\R^d)^7\times(\R^d)^7$,
there is a collision-free classical solution of the equations in
Theorem~\ref{thm:main} for all $t\in\R$.
\end{lemma}

The proof in \texttt{Main/SevenGlobal.lean} is independent of
Proposition~\ref{prop:seven-high} and Lemma~\ref{lem:reduction}.
Here is its argument. The conserved angular momentum about the center
of mass is a sum of six Jacobi wedges. For $d\ge12$ its generic rank
is twelve, so the closest-pair argument at the end of
Appendix~\ref{sec:seven-high} applies.

In dimensions ten and eleven the generic rank is ten. Deleting one
wedge now leaves a rank bound of ten, which gives no contradiction.
Instead, take two disjoint pairs or the two internal coordinates
of a triple as the first two Jacobi coordinates. The remaining four
wedges have sum of rank at most eight. Almost surely the conserved
matrix has some positive distance $\delta$ from that closed set,
since a minor of order ten is nonzero for a suitable choice of five
positions and five momenta along distinct axes. Thus the two deleted
wedges cannot both have norm less than $\delta/2$.

Following the stopping rule in the preprint submitted by Tanaka
\cite[Section 3]{T}, extended to general dimension in
\cite[Section 4]{G}, we use the first time a pair energy
reaches $-v^2$ or a triple diameter falls to $2A v^{-2}$, for a
sufficiently large fixed $A$. Up to and
including the stop, pairs shorter than $A v^{-2}$ are disjoint.
Two such pairs sharing a particle would give a triple of diameter
strictly below $2A v^{-2}$ by the triangle inequality.

Up to the stop, a pair shorter than $v^{-2}$
has internal angular momentum $O(1/v)$, even if its internal speed
is much greater than $v$. Indeed the relative kinetic energy at
distance $r$ is $O(v^2+1/r)$, so the wedge is $O(rv+\sqrt r)$.
Thus two disjoint pairs shorter than $v^{-2}$ are impossible for large $v$.

Select a pair of length $O(v^{-2})$ for which neither member has
another neighbor closer than $A v^{-2}$. A pair of internal energy
at most $-v^2/2$ is this close by the choice of $A$. For an enlarged
triple of diameter at most $(2A+6)v^{-2}$, choose a member with such
a close partner if one exists,
even if the partner lies outside the triple. Otherwise choose any two
members. In the triple case some third member is then within
$O(v^{-2})$ of the selected pair's center.

The selected pair has center speed $O(v)$ and wedge $O(1/v)$.
For lengths below $v^{-2}$ this follows from the pair speed bound
and the energy estimate above. At greater or equal lengths both
members satisfy the single-body speed bound $O(v)$. No disjoint pair
can be shorter than $v^{-2}$, since deleting its wedge and the
selected one would contradict the gap. Each other body therefore
has speed $O(v)$, also relative to the pair center. The triple rank
bound forces its distance $R$ from that center to be at least $c/v$
for some $c>0$ independent of $v$.

This excludes even the enlarged triple, hence also the triple stop. On an interval where a pair
has internal energy at most $-v^2/2$, the normalized work integrand for any third body
of relative speed $w$ satisfies
\[
                 \frac{w}{v^6 R^4}=O(1/v).
\]
On a fixed time horizon its integral cannot reach the fixed positive
threshold required at a pair stop. By the stopping alternative
\texttt{NBody.pay\_or\_confined}, a failure of continuation would
therefore allow arbitrarily small pair separations within the horizon
while all the pre-stop bounds hold from time zero through each such
approach. At each fixed scale and horizon, the initial states admitting
such approaches form a null set by \texttt{NBody.confined\_null}.
This is the generalization in \cite[Section 4]{G} of the five-body
estimate \cite[Proposition 2.3(ii)]{T}.
Positive integer scales and horizons
suffice, so their union is null. Exhaustion and time reversal give
the assertion in both directions.

\section{Lean proofs for visits, crossing charges and departures}\label{sec:low-lean}

Use the scales of Section~\ref{sec:proof} and the definitions of
$E(M,T)$, schedules, $B$ and $H$ in Appendix~\ref{sec:lean}.
The first two results give premises (1) and (3) of
Lemma~\ref{lem:reduction}. Each allows its own exceptional set $D_v$
of initial states, with Lebesgue outer volume $\vol(D_v)\to0$.
All estimates are uniform outside the indicated set.

\begin{lemma}\label{lem:schedules}
Take $(N,d)=(6,4),(6,5)$ or $(7,7)$, positive masses,
the Newtonian potential ($\alpha=1$), $M>0$ and $T\ge0$.
There are $C>0$, $\eta(v)\to0$ and sets $D_v$ as above such that
for all sufficiently large $v$ every state in $E(M,T)\setminus D_v$
admits a schedule with bounds $C,\eta(v)$.
\end{lemma}

\begin{lemma}\label{lem:charges}
Take $(N,d)=(6,4),(6,5)$ or $(7,7)$, positive masses,
the Newtonian potential ($\alpha=1$), $M>0$ and $T\ge0$.
For each $C>0$ and each real function $\eta(v)\to0$ there are
$K>0$, $\rho(v)\to0$ and sets $D_v$ as above such that for all
sufficiently large $v$ the following holds for every state in
$E(M,T)\setminus D_v$. On every schedule with bounds $C,\eta(v)$
there are $f_i\ge0$ with $\sum_i f_i\le\rho(v)$ and
\[
 \Delta B_i\le K\left(|\Delta H_i|+\ell_i v^{1.20}/(sv^2)+f_i\right)
\]
on each visit of duration $\ell_i$, with exit minus entry differences.
\end{lemma}

The schedule in Lemma~\ref{lem:schedules} need not specify a first hit.
For departures we give a separate formulation of the bound used
in Lemma~\ref{lem:flight}. At each time take the largest rate
\eqref{eq:rate} over all eligible ordered triples, including all ties
for the closest pair, or zero if none qualify.

\begin{lemma}\label{lem:outgoing}
Take $(N,d)=(6,4),(6,5)$ or $(7,7)$, positive masses,
the Newtonian potential ($\alpha=1$), $M>0$ and $T\ge0$.
Fix $c>0$ and $C>0$. Require $S'>0$, $s\le S\le2s$, $Q\ge q$,
each component of spin bounded in absolute value by $C\lambda$,
all outer positions and velocities of norm at most $Cv$,
$e_{ij}\le-cv^2$ for the chosen closest pair and
$cv^{.40}\le |p|\le Cv$.
There are $\eta(v)\to0$ and sets $D_v$ with
$\sum_{j\ge0}\vol(D_{2^jv})\to0$ as $v\to\infty$.
For all sufficiently large $v$, every state in $E(M,T)\setminus D_v$,
every $0<\tau\le T$ and every solution from that state regular on
$[0,\tau)$, the time integral of this largest rate on $[0,\tau)$
is at most $\max(0,\eta(v))$.
\end{lemma}

The open endpoint can be the end of the orbit. The sum covers the
whole speed window, including $|p|\asymp v$. In
\texttt{Flight/EndLaws.lean}, \texttt{departures\_lifetime}
uses a separate exception at each scale. The auxiliary
\texttt{departures} instead bounds all compact regular prefixes at
all dyadic scales outside one common exceptional set of vanishing
volume. Neither estimate requires the times to lie in a visit.

\end{appendices}

\end{document}